\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage[a4paper,textwidth=6.55in,centering,top=.90in,bottom=.86in,headheight=23pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{booktabs,array,tikz,fancyhdr,titlesec,enumitem}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\usepackage[nocompress]{cite}
\usepackage[breaklinks=true]{hyperref}
\usepackage{bookmark}
\colorlet{ink}{black}
\definecolor{mediumgray}{gray}{0.35}
\definecolor{lightarc}{gray}{0.61}
\definecolor{muted}{gray}{0.45}
\hypersetup{hidelinks,bookmarksnumbered=true,
 pdftitle={The sharp universal exponent for asymptotic tensor rank},
 pdfauthor={Josh Alman, Austin Conner, Mateusz Michałek, Virginia Vassilevska Williams},
 pdfsubject={Spectral geometry and sharp bounds for three-tensors}}
\fancypagestyle{first}{\fancyhead{}\cfoot{\small\thepage}}
\titleformat{\section}{\Large\bfseries}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{14pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 2pt}{4pt}
\titlespacing*{\paragraph}{0pt}{7pt plus 1pt minus 1pt}{.6em}
\allowdisplaybreaks[1]
\newtheoremstyle{statement}{7pt}{6pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\rk}{\mathrm R}
\newcommand{\arank}{\widetilde{\mathrm R}}
\newcommand{\cat}{\mathrm{CAT}(0)}

\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\WW}{\mathcal W}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{The sharp universal exponent for\\[2pt]asymptotic tensor rank}
\author{Josh Alman\thanks{Columbia University}\qquad
        Austin Conner\thanks{Harvard University}\qquad
        Mateusz Micha{\l}ek\thanks{University of Konstanz}\qquad
        Virginia Vassilevska Williams\thanks{Massachusetts Institute of Technology}}
\date{}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\fontsize{22}{26}\selectfont\bfseries \@title\par}
    \vspace{10pt}
    {\@author\par}
    \vspace{5pt}
    {\small\@date\par}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\thispagestyle{first}
\begin{abstract}
We prove that every tensor in $(K^n)^{\otimes3}$ has asymptotic rank at
most $n^{2/\sqrt3}$ over every field $K$. This matches the known lower
bound and determines the universal asymptotic rank exponent. We also
determine the sharp exponent for rectangular formats. When the logarithms
of the dimensions form a triangle, the answer is the diameter of its
smallest enclosing disk. The proof compares the diagonal rate of three
rays in a spectral cone with half the perimeter of a planar triangle.
Polynomial multiplication controls the contribution of one ray.
A single inequality for overlapping arcs proves the comparison both
for Gaussian projections and for the original rays. As an application,
we show that the largest possible failure of additivity under direct
sums is approached even among symmetric zero-one tensors whose exponents
approach $2/\sqrt3$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Tensor rank measures the cost of computing a bilinear map. Asymptotic
rank measures that cost under repetition. It is the growth rate of the
rank of Kronecker powers, and it governs recursive algorithms built
from a fixed tensor. The most prominent example is matrix multiplication,
whose exponent $\omega$ is determined by the asymptotic rank of a single
small tensor \cite{Str86,Str88,Str91}. Asymptotic rank matters beyond
matrix multiplication as well. For instance, Bj\"orklund and Kaski
\cite{BK} and Pratt \cite{Pratt} showed how sufficiently small asymptotic
rank for particular families of tensors would give faster algorithms for
Set Cover. This paper determines, at the level of exponents, the answer
to the following basic question for three-tensors.
\begin{quote}\itshape
How fast can the ranks of tensor powers grow if we know only the
dimensions of the original tensor?
\end{quote}

\paragraph{Asymptotic rank and the universal exponent.}
Let $K$ be a field. A pure
three-tensor has the form $u\otimes v\otimes w$, and the rank
$\rk_K(T)$ is the minimum number of pure tensors summing to $T$.
Write $S\boxtimes T$ for the tensor product with corresponding
factors grouped together (the Kronecker product), and $T^{\boxtimes m}$ for the $m$-fold power. A flattening groups two of the three factors into one,
viewing the tensor as a matrix. Its matrix rank is the \emph{local rank}
at the remaining factor and is a lower bound on $\rk_K(T)$.
A \emph{restriction} applies a linear map to each factor. It cannot
increase rank, even after taking Kronecker powers.

A tensor in $(K^n)^{\otimes3}$ has side length $n$ and rank at most $n^2$
by expansion in two bases. For the standard basis $e_1,\ldots,e_n$,
the diagonal tensor
$\sum_{i=1}^n e_i\otimes e_i\otimes e_i$ has rank $n$. Its $m$th power
has rank exactly $n^m$ by flattening. To compare growth rates we use
the \emph{asymptotic rank}, which exists by submultiplicativity,
\[
 \arank_K(T)=\lim_{m\to\infty}\rk_K(T^{\boxtimes m})^{1/m}
            =\inf_{m\ge1}\rk_K(T^{\boxtimes m})^{1/m}.
\]
The \emph{universal asymptotic rank exponent} in cubic format is
\[
 \sigma_K=\sup_{n\ge2}\ \sup_{0\ne T\in(K^n)^{\otimes3}}
                    \log_n\arank_K(T).
\]
Here cubic refers to the format. No symmetry is imposed on $T$.
By the two examples above, $1\le\sigma_K\le2$. In the notation of
Kaski and Micha\l ek \cite{KM}, $\sigma_K=\sup_{n\ge2}\sigma(n)$,
where $\sigma(n)$ is the worst-case exponent of tensors of side $n$.
Zhou \cite{Zhou} writes $\sigma_3(K)$ for the same quantity.

\paragraph{The asymptotic rank conjectures.}
The universal exponent is closely related to two conjectures about
asymptotic rank (both recently refuted by OpenAI's lower bound for
matrix multiplication \cite{OM}).
A tensor is \emph{tight} if in suitable bases one can assign distinct
integer labels within each factor so that the labels sum to zero at
each nonzero coefficient. A tensor in $(K^n)^{\otimes3}$ is \emph{concise}
if its three local ranks are all $n$. Strassen's asymptotic rank
conjecture \cite[Conjecture~5.3]{Str94}, as formulated by Conner,
Gesmundo, Landsberg, Ventura and Wang \cite[Conjecture~1.4]{CGLVW},
predicts that every concise tight tensor in $(\mathbb C^n)^{\otimes3}$
has asymptotic rank $n$.
The corresponding question for arbitrary three-tensors appears in
\cite[Problem 15.5]{BCS}. An affirmative answer, the extended asymptotic
rank conjecture \cite[Conjecture~2]{KM}, would imply $\sigma_{\mathbb C}=1$.
Thus $\sigma_K$ measures how far the worst case is from the prediction
of the extended conjecture.

\paragraph{Matrix multiplication and the known bounds.}
Let $\mathrm{MM}_q$ denote the tensor of multiplication of two
$q\times q$ matrices. We use the tensor-rank definition
$\omega_K=\inf_{q\ge2}\log_q\rk_K(\mathrm{MM}_q)$ of the matrix
multiplication exponent. Since
$\mathrm{MM}_q^{\boxtimes m}\simeq\mathrm{MM}_{q^m}$, we have
$\arank_K(\mathrm{MM}_q)=q^{\omega_K}$. Indeed padding to a power of
any fixed matrix size gives the upper bound, and the infimum gives
the lower bound. Since each factor of $\mathrm{MM}_q$ has dimension
$q^2$, this gives $\sigma_K\ge\omega_K/2$. Conversely, Strassen's
reduction, in the explicit form given in the proof of
\cite[Lemma~25]{KM}, restricts $\mathrm{MM}_{n^2}$ to $T^{\boxtimes3}$
for every tensor $T$ of side $n$. Thus
\[
              \omega_K/2\le\sigma_K\le 2\omega_K/3.
\]
Since Strassen showed $\omega\le\log_2 7$ \cite{Str69}, the exponent
has been improved many times. From 1986 until 2026 every improvement
came from his laser method \cite{Str86} and its descendants, beginning
with Coppersmith and Winograd \cite{CW} and culminating in
$\omega<2.371177$ \cite{Dupont}. See also \cite{AVW,CGLV} for a refinement
and for further families of tensors suited to the method. In 2026 this changed.
OpenAI \cite{OU} used polynomial multiplication to prove
$\omega_{\mathbb C}\le9/4$. L\"u \cite[Corollary 4.1]{Lu} extended
the bound to algebraically closed fields of arbitrary characteristic
by separating blocks that share a tensor factor. Amanov, van den Berg
and Zuiddam \cite[Theorem 1.1]{ABZ} proved the bound over every field.
Pass \cite{Pass} gave a constructive proof using polynomial packings.
For rectangular products and the limitations of the method see
\cite{Uz,ABZ}. OpenAI \cite{OM} proved the matching lower bound,
establishing $\omega_K=9/4$ over every field.

This result refutes both the tight and the extended asymptotic rank
conjectures. Indeed, the support of $\mathrm{MM}_q$ in the standard
bases consists of triples $((i,j),(j,k),(k,i))$ with $0\le i,j,k<q$.
The labels $i-qj$, $qj-q^2k$ and $q^2k-i$ are injective within their
respective factors and sum to zero on this support. Each flattening
has $q^2$ nonzero rows with disjoint supports. Thus $\mathrm{MM}_q$
is concise and tight. Both conjectures predict asymptotic rank $q^2$,
whereas $\arank_{\mathbb C}(\mathrm{MM}_q)=q^{9/4}>q^2$ for every $q\ge2$.

Kaski \cite{Kaski} asked how far the general upper bound could be improved.
Alman and Li \cite[Theorem~5 and Problem~41]{AL} gave a saving for every
fixed $n\ge3$ and asked for one uniform in $n$. Brand et al.\
\cite{Brand} gave a graph-theoretic proof of Strassen's bound and
extended the method to higher order. Khoruzhii \cite{Kh} bounded
asymptotic rank by the square root of the product of the dimensions
in arbitrary order. Liu \cite[Theorem 1.1]{Liu} proved the uniform
bound $\sigma_K\le\omega_K/\sqrt3$ over every field. Independently,
Zuiddam \cite[Theorem 1.2]{Zui} proved this bound over $\mathbb C$.
Substituting $\omega_K=9/4$ in these bounds yields
$9/8\le\sigma_K\le3\sqrt3/4$.

Alman, Micha\l ek, and Vassilevska Williams \cite[Theorem~1.1]{AMVW}
then narrowed the interval to
\[
       \frac{2}{\sqrt3}\le \sigma_K\le\frac{10161}{8503}<1.195.
\]
Their lower bound comes from a Euclidean spectral invariant on an
equilateral triangle. The same triangle occurs at $m=1$ in Zhou's
construction with $m,m,1$ factors at three sites \cite[Theorem~5.23]{Zhou}.
The upper bound of \cite{AMVW} uses a radial optimization in a tangent cone,
followed by a finite cover of the remaining parameter space. Table~\ref{tab:bounds} summarizes these bounds.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.227\linewidth}p{.254\linewidth}p{.452\linewidth}@{}}
\toprule
Lower bound on $\sigma_K$ & Upper bound on $\sigma_K$ & Source\\
\midrule
$1$ & $2$ & Diagonal tensor and expansion in two bases\\
$\omega_K/2$ $[=1.125]$ & $2\omega_K/3$ $[=1.5]$ & Matrix multiplication and Strassen's reduction \cite{Brand,KM}\\
 & $\omega_K/\sqrt3$ $[\approx1.2990]$ & Liu \cite{Liu}, over $\mathbb C$ also Zuiddam \cite{Zui}\\
$2/\sqrt3$ $[\approx1.1547]$ & $10161/8503$ $[\approx1.1950]$ & Alman, Micha\l ek, and Vassilevska Williams \cite{AMVW}, lower bound also Zhou \cite{Zhou}\\
\midrule
$2/\sqrt3$ & $2/\sqrt3$ & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular}
\caption{Bounds on the universal asymptotic rank exponent $\sigma_K$.
Values in brackets use $\omega_K=9/4$ \cite{ABZ,OM}.}\label{tab:bounds}
\end{table}

\newpage
\subsection{Our result}
We close the remaining gap.

\begin{theorem}\label{thm:main}
For every field $K$, every positive integer $n$, and every
$T\in(K^n)^{\otimes3}$,
\[
                  \arank_K(T)\le n^{2/\sqrt3}.
\]
Consequently $\sigma_K=2/\sqrt3=1.154700538\ldots$ over every field.
\end{theorem}

The matching lower bound $\sigma_K\ge 2/\sqrt3$ is due to
Alman, Micha\l ek, and Vassilevska Williams \cite[Theorem 1.1(2)]{AMVW}.
It also follows from Zhou's odd-order theorem \cite[Theorem~5.23]{Zhou}.
The lower bound in \cite{AMVW} holds for every sufficiently large
side length. More precisely, for every $\eps>0$ there is an $n_0$ such
that for each $n\ge n_0$ some tensor of side $n$ has asymptotic rank
greater than $n^{2/\sqrt3-\eps}$. Thus the supremum of
$\log_n\arank_K(T)$ over nonzero tensors of side $n$ converges to
$2/\sqrt3$ as $n\to\infty$. By restricting each factor to the image of
the corresponding flattening into that factor and padding, the upper
bound holds with $n$ replaced by the largest of the three local ranks.

We note three features of Theorem~\ref{thm:main}.

\paragraph{Independence from $\omega$.}
Our proof uses polynomial multiplication directly and is independent
of the value of $\omega_K$. In particular, since $\omega_K/2=9/8<2/\sqrt3$,
square matrix multiplication tensors are not extremal for large side
lengths. This already follows from the lower bound of \cite{AMVW}.

\paragraph{An analytic proof of extremality.}
We retain the spectral reduction of \cite{AMVW}, but in place of its
finite cover we prove an inequality for every radial placement
(Theorem~\ref{thm:stat}). This gives an analytic proof that the
equilateral example is extremal.

\paragraph{Other descriptions of the worst case.}
Kaski and
Micha\l ek \cite[Theorem 6]{KM} constructed an explicit universal sequence
of zero-one tensors over infinite fields. Theorem~\ref{thm:main} identifies
the limiting exponent of that sequence. Christandl, Hoeberechts, Nieuwboer,
Vrana, and Zuiddam \cite{CHNVZ} characterized asymptotic rank by
polynomials. In particular the near-extremal tensors in the lower bound
form a nonempty Zariski open set for every sufficiently large side length
\cite[Corollary 4.2]{AMVW}.

Theorem~\ref{thm:main} leaves open whether a tensor of side $n\ge2$
attains equality. Section~\ref{sec:further} shows that such a tensor
would have to be concise, and discusses attainment of the supremum in
a fixed format.

\paragraph{Unequal dimensions.}
The same comparison lets us keep track of all three dimensions.
Write $\operatorname{Area}(a,b,c)$ for the area of the triangle with
side lengths $a,b,c$ whenever these lengths form a nondegenerate triangle.
For $a\ge b\ge c\ge0$ write $\mathcal T_n(a,b,c)$ for the tensors over
$K$ of dimensions at most $n^a\times n^b\times n^c$. We allow real
exponents and round dimensions down. Define
\[
 \sigma_K(a,b,c)=\sup_{n\ge2}\ \sup_{0\ne T\in\mathcal T_n(a,b,c)}
                   \log_n\arank_K(T).
\]
Thus $\sigma_K(1,1,1)=\sigma_K$.

\begin{theorem}[Rectangular formats]\label{thm:rect}
Let $a\ge b\ge c\ge0$ and $n\ge2$. Over every field $K$, every tensor $T$
of dimensions at most $n^a\times n^b\times n^c$ satisfies
\[
 \arank_K(T)\le n^{U(a,b,c)},\qquad
 U(a,b,c)=
 \begin{cases}
 a & a^2\ge b^2+c^2,\\[4pt]
 \displaystyle\frac{abc}{2\operatorname{Area}(a,b,c)}
     & a^2<b^2+c^2 .
 \end{cases}
\]
Moreover, the sharp exponent satisfies
\begin{equation}\label{eq:rectsharp}
 \lim_{n\to\infty}\ \sup_{0\ne T\in\mathcal T_n(a,b,c)}
    \log_n\arank_K(T)=\sigma_K(a,b,c)=\min\{b+c,U(a,b,c)\}.
\end{equation}
\end{theorem}

We extend $U$ by symmetry to all nonnegative triples.
When $a<b+c$, the sharp exponent is the diameter of the smallest disk
containing the triangle. For a right or obtuse triangle the longest
side is a diameter. For an acute triangle the disk is bounded by the
circumcircle. For example, $U(1,1,1)=2/\sqrt3$ and
$\sigma_K(4,3,3)=9/\sqrt5>4$. When $a>b+c$, expansion in two bases
gives the stronger exponent $b+c$.

In particular, if $r_0\ge r_1\ge r_2$ are the local ranks of a nonzero
tensor, restricting to the flattening images gives
\[
 (\log r_0)^2\ge(\log r_1)^2+(\log r_2)^2
       \quad\Longrightarrow\quad \arank_K(T)=r_0 .
\]
For example, it suffices that $r_1,r_2\le r_0^{1/\sqrt2}$. Via rectangular
matrix multiplication Liu obtained the sufficient condition
$r_1,r_2\le r_0^{\sqrt5/4}$ in this symmetric case
\cite[Theorem 3.1 and Corollary 3.4]{Liu}.

\begin{cor}[When a flattening suffices]\label{cor:disk}
Fix a field $K$ and $0\le u,v\le1$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For every integer $D\ge2$, every tensor of local ranks $D,r_1,r_2$
with $r_1\le D^u$ and $r_2\le D^v$ has asymptotic rank $D$.
\item $u^2+v^2\le1$.
\end{enumerate}
If $u^2+v^2>1$, then $U(1,u,v)>1$. For every
$0<\eta<U(1,u,v)-1$ and every sufficiently large integer $D$,
the tensors $T$ of format $D\times\lfloor D^u\rfloor\times\lfloor D^v\rfloor$
with all three local ranks full and
\[
                          \arank_K(T)>D^{1+\eta}
\]
form a nonempty Zariski open set. This set is dense if $K$ is infinite.
\end{cor}

Tomar \cite[Theorems~A and~B]{Tomar} proved sufficiency on a region
containing $u^2+v^2\le4/5$ under hypotheses (H1)--(H6), (H9) and (H10)
of \cite[Section~2.3]{Tomar}. Under (H1), (H4)--(H8) and (H11), he
obtained generic counterexamples outside the unit disk over infinite
fields for infinitely many $D$ \cite[Proposition~1.1]{Tomar}.

The smallest enclosing disk also appears in Zuiddam's lower bound
over $\mathbb C$ \cite[Theorem~1.6(ii)]{Zui}. Let $s(m)$ be the least
number of squares of complex bilinear forms needed to express
$(\sum_{i=1}^m x_i^2)(\sum_{j=1}^m y_j^2)$. Zuiddam's bound assumes
$\lim_{m\to\infty}\log_m s(m)=\sqrt2$. His dichotomy
\cite[Theorem~1.4]{Zui} leaves $1$ as the only other possible limit.
Using the Euclidean price theorem \cite{OE}, Sra
\cite[Corollary~3.3, (3.6)]{Sra} obtained $s(m)\ge m^{\sqrt2-o(1)}$,
which rules out $1$. Our proof works directly over every field.

\paragraph{Direct sums.}
For a direct sum of $p$ tensors, the asymptotic rank is at least
the largest asymptotic rank of a summand. We show that the ratio to
the sum of the individual asymptotic ranks can approach $1/p$ even
for concise symmetric zero-one tensors, each with exponent approaching
$2/\sqrt3$ (Corollary~\ref{cor:sum}).

\subsection{Overview of the proof}
\paragraph{Spectral points as geometry.}
Strassen's asymptotic spectrum \cite{Str86,Str88,Str91} describes
asymptotic rank using \emph{spectral points}. These are normalized
tensor invariants that are monotone under restriction, additive on
direct sums and multiplicative on grouped tensor products.
The asymptotic rank of $T$ is the maximum of $\phi(T)$ over all spectral
points $\phi$. We recall the precise statement in Section~\ref{sec:reduction}.
The midpoint inequality of \cite[Theorem C.1]{Claude} and the extension
and Euclidean representation theorems of \cite{OE} allow one to view
tensor factors as positions in a metric space of nonpositive curvature.
We use the formulation in \cite[Sections 2--5]{AMVW}.

Each spectral point admits a geometric description in which tensor
factors occupy positions. A nonzero tensor $T$ at a list $X$ of
positions has a logarithmic value $H(T;X)$, called its \emph{price}.
Throughout the paper $\log$ denotes the natural logarithm. We measure
binary labels in units of $\log 2$. The distance between two positions
is the price of the $2\times2$ identity matrix between them divided by
$\log 2$. For three positions the \emph{diagonal rate} $\delta$ is
the price of one binary index shared by all three, again divided by
$\log 2$.

\paragraph{Why the constant is a triangle ratio.}
Work in a complete geodesic $\cat$ spectral extension of the three
positions $a_0,a_1,a_2$ (Section~\ref{sec:reduction}). Write
$X=(a_0,a_1,a_2)$ and $L=\min_o\sum_{i=0}^2 d(o,a_i)$, where $o$
ranges over the entire extension. When $\delta>0$, normalizing the
prices by $H(T;X)=\delta\log\phi_X(T)$ gives a spectral point $\phi_X$
on the distinct positions. The format formula \cite[Lemma 3.5]{AMVW} gives
\[
 \frac L\delta
   =\sup_{m\ge1}\ \sup_{0\ne T\in(K^{2^m})^{\otimes3}}
                       \frac{\log_2\phi_X(T)}{m}.
\]
Here coincident factors are grouped. The ratio $L/\delta$ therefore describes the
largest exponent approached by this invariant as the format varies.
See also Zhou's capacity formula \cite[Theorem 3.23]{Zhou}.
In a Euclidean plane $\delta$ is half the perimeter of the triangle.
For an equilateral triangle of side one the center gives $L=\sqrt3$
and $\delta=3/2$, so the ratio is $2/\sqrt3$.
This is the lower bound of \cite{AMVW}. The upper bound amounts to
showing that $L/\delta\le2/\sqrt3$ for every spectral point.

\paragraph{The comparison theorem.}
To see the difficulty in proving the upper bound, take a minimizing
point and consider the initial directions from it to the vertices.
These directions and their positive multiples lie in the tangent
cone at the minimum. If no vertex is at the minimum, the first
variation of distance forces the pairwise angles to be at least
$120^\circ$. In a plane they would all be $120^\circ$. In a cone they can
all be larger. The comparison of the individual distances goes in the
desired direction, but a general triangle inequality for the common
label \eqref{eq:tri} gives an \emph{upper} bound by half the actual perimeter. What we
need is a lower bound by half a different perimeter, computed on the
balanced planar directions. With equal weights these are three planar
unit vectors at $120^\circ$ to one another. Theorem~\ref{thm:stat}
proves the comparison for all positive weights for which the origin
minimizes the weighted sum of squared distances to the unit tips.
We call such weights \emph{stationary} (Definition~\ref{def:stat}).
For unit directions $X_0,X_1,X_2$ in a spectral cone over an algebraically
closed field, stationary $\lambda$, and planar unit vectors $w_i$ with
$\sum_i\lambda_iw_i=0$, the theorem states that for all radii $r_i\ge0$,
\[
 \delta\big(\{0,r_0X_0,r_1X_1,r_2X_2\}\big)
 \ge \tfrac12\sum_{i<j}|r_iw_i-r_jw_j|.
\]
Allowing unequal weights lets us vary the comparison triangle while
keeping the actual rays fixed. The proof of Theorem~\ref{thm:stat}
exploits this freedom.

Only the uniform weights are needed to deduce Theorem~\ref{thm:main}
(Section~\ref{sec:deduction}). Normalize the original positions $a_i$
to common rate one, take $o$ minimizing $L$, and put $\rho_i=d(o,a_i)$.
If $o$ is one of the $a_i$, then $L\le2/\sqrt3$ by \cite[Lemma 5.3]{AMVW}.
Otherwise first variation at $o$ shows that the uniform weights are
stationary for the directions from $o$ to the $a_i$. Inserting $o$
preserves the rate, and the uniform balancing vectors meet at angles
$2\pi/3$, so
\[
 1\ge\tfrac12\sum_{i<j}\sqrt{\rho_i^2+\rho_i\rho_j+\rho_j^2}
 \ge\tfrac{\sqrt3}{2}\sum_i\rho_i.
\]
Hence $L\le2/\sqrt3$. Placing a dimension-$n$ identity matrix between $o$
and each $a_i$ and restricting by the coefficient map at $o$ gives
$\log\phi(T)\le L\log n$ \cite[Lemma 3.1]{AMVW}, and maximizing over
$\phi$ proves the theorem over algebraically closed fields. A descent
argument then gives every field. For Theorem~\ref{thm:rect} we minimize
the sum of distances with weights $a,b,c$. The balanced vectors
multiplied by their weights are the edges of a closed triangle.
Centering this triangle in its smallest disk gives the desired estimate.

\paragraph{Proving the comparison.}
Place one point, or \emph{mark}, on each ray. Fix one of the three
rays as the \emph{pivot}. Its \emph{gain} is the increase in diagonal
rate when its mark is added to the other two marks and the origin.
We use two facts about this gain.

\begin{enumerate}
\item In the two inverse radii of the other marks the gain has convex
upper level sets (Proposition~\ref{prop:gain}). The proof uses a change of variables in polynomial
multiplication and a matching of input widths
(Section~\ref{sec:gain}).
\item After taking a tangent at a nonzero point, a Euclidean line
splits off. We partition the directions in the Euclidean factor into
cells by finitely many hyperplanes. In a flat the value on a cell is
the probability that some projected Gaussian score exceeds its threshold.
Here we weight the standard Gaussian $G$ by $(V\cdot G)_+$ for a fixed
unit vector $V$ and condition on the cell. For a common direction $W$ with
$W\cdot G>0$ almost surely on the cell, the pivot gain has convex
upper level sets in the shifts $u_i$ of the other marks along $-W$
(Lemma~\ref{lemma:cellgain}). As the cell shrinks around $W$, suitably
scaled shifts give constant threshold changes in the limit.
\end{enumerate}

Both facts rule out a positive comparison error in the same way.
At a worst configuration a smooth function would touch the gain
from below. We find a line along which this function increases in both
directions, forcing the gain to be larger at both ends of a short
segment than at its midpoint. In both settings
the function is a difference of two arc overlaps. The circle is a
circumcircle for the threshold lines and an incircle for the radial
marks (Figure~\ref{fig:contact}).

The main obstacle is that a maximizing weight can be on the boundary
of the stationary weights. Taking another tangent can restore
stationarity, but also changes the comparison triangle. We control
this change by the decrease in a penalty measuring the densities of
the projected Gaussian scores at zero.

\subsection{Further related work}
\paragraph{Geometry of the spectrum.}
For background on spectral points see \cite{WZ}. Examples include
the quantum functionals of \cite{CVZ} and the three-factor spectral
points of \cite{ALP}. Sakabe, Do\u gan and Walter \cite{SDW} proved
that Strassen's support functionals coincide with the quantum
functionals over $\mathbb C$. Vrana and Zuiddam \cite[Theorem 1.1]{VZ}
proved that for each order $k\ge2$ the spectrum of complex
$k$-tensors is contractible. Zhou \cite[Theorem 1.5(3)]{Zhou} proved path-connectedness
over every field.

\paragraph{Other formats and graph tensors.}
Related geometric bounds for unequal local dimensions, higher-order
tensors and graph tensors appear in
\cite{CVZG,Liu,Zui,Zhou0,Zhou,Tomar,WCLG}. Two recent works give
conditions for the three-block lower bound, obtained by grouping the vertices into three blocks \cite{WCLG,Zhou}, to be sharp for weighted graph
tensors. Winters \cite{Winters} studies large nearly equal increments
on a triangle, using polynomial multiplication and correlated signs.
Grenfell \cite{Grenfell} studies graphs whose maximum cut carries
nearly all the weight. Winters assumes spectral, geometric and continuum results.
Grenfell's geometric theorem is unconditional, and his tensor
application assumes spectral and rectangular matrix multiplication results. Rumiantsev \cite{Rumi} uses
a shared binary label in a tangent cone to determine the asymptotic
ranks of two seven-vertex graph tensors. Here the central issue is that
three directions in a tangent cone need not lie in a common plane.

\subsection{Organization}
Section~\ref{sec:reduction} deduces the rank bounds from the stationary
comparison. Sections~\ref{sec:gain} and~\ref{sec:transfer} prove the
two gain inequalities. Section~\ref{sec:circle} gives the common circle
calculation. Sections~\ref{sec:signed} and~\ref{sec:radial} apply it
to finite cells and to the original rays, respectively.
Section~\ref{sec:further} treats direct sums and equality.

\section{Spectral points and stationary triples}\label{sec:reduction}

\subsection{Spectral values}
A \emph{restriction} applies a linear map to each factor. A direct sum
uses disjoint blocks in every factor. A spectral point
$\phi$ is a nonnegative function on tensors with a fixed set of at least two factor
labels. It is monotone under restriction, additive on direct
sums and multiplicative on $\boxtimes$, and takes the values $0,1$ on
zero and nonzero decomposable tensors, respectively. A matrix
flattening rank is an example. Strassen's theorem
\cite{Str88,WZ} states that $\arank_K(T)=\max_\phi\phi(T)$.

We recall the geometric results of
\cite[Sections~2--5]{AMVW}. They use the midpoint inequality
of Claude \cite[Theorem~C.1]{Claude} and the extension and Euclidean
theorems of OpenAI \cite{OE}. A \emph{spectral space} assigns a
logarithmic value $H(T;X)$, abbreviated $H(T)$, to a nonzero tensor placed at a finite list $X$
of points. Factors at the same point are grouped, and inserting a
one-dimensional factor changes nothing. For a finite nonempty set $A$
the \emph{diagonal rate} is
\[
 \delta(A)=H\bigl(\Delta_A(2)\bigr)/\log 2,\qquad
 \Delta_A(q)=\sum_{j=1}^q\bigotimes_{a\in A} e_j .
\]
Here $e_j$ are the standard basis vectors and logarithms are natural
unless a base is indicated. On $A$ of positive diameter,
$H=\delta(A)\log\phi_A$ for a spectral point $\phi_A$ on $A$.
The values agree on sublists after scalar insertion and add on Kronecker products. Nonzero tensors
at a single point have value zero. We use $\delta$ on lists as well,
ignoring repetitions. It is monotone under inclusion, since a
diagonal factor can be removed by a linear functional.

The distance $d(a,b)$ is $\delta(\{a,b\})$. Indeed, starting from
$H=\log\phi$ on the original positions, this prescription gives a metric after identifying
points at distance zero. The identity of size $q$ between two points
has value $d(a,b)\log q$. It can transport a $q$-dimensional factor
between them, so moving a single point changes $\delta$ by at most
the distance moved. We call this the transport bound. More generally, by \cite[Lemma 3.1]{AMVW}, for a tensor of dimensions $n_i$
at $a_i$, and any auxiliary point $o$,
\begin{equation}\label{eq:star}
 H(T)\le\sum_i d(o,a_i)\log n_i .
\end{equation}
To see this, put one identity of size $n_i$ between $o$ and each $a_i$
and contract at $o$ with the coefficients of $T$. If $o=a_i$, the
corresponding index is an output of this map.

Every spectral space extends, preserving all old values, to a complete
geodesic CAT(0) space in which the logarithmic values are jointly convex
along geodesics \cite[Theorem~3.3]{AMVW}. In a CAT(0) space squared
distance satisfies
\[
 d(z,[x,y]_t)^2\le (1-t)d(z,x)^2+t d(z,y)^2-t(1-t)d(x,y)^2
\]
for the point $[x,y]_t$ at fraction $t$ of the segment. Adjoining a point
of the closed convex hull of a list leaves its diagonal rate unchanged,
by convexity, repetition and continuity. We also use two facts from
\cite[Theorem~3.6 and (8.3)]{AMVW}. On any isometrically embedded
Euclidean space the price is the normalized mean width
\begin{equation}\label{eq:flat}
 \delta(A)=\WW(A):=\sqrt{2\pi}\,\E\max_{x\in A}G\cdot x
\end{equation}
for a standard Gaussian $G$. On a planar triangle this is half its
perimeter, as follows by integrating the projections of the three
edges. In any spectral space \cite[Lemma 3.9]{Zhou} gives
\begin{equation}\label{eq:tri}
 \delta(\{x,y,z\})\le\tfrac12\big(d(x,y)+d(y,z)+d(z,x)\big).
\end{equation}

\subsection{The stationary comparison}
The tangent cone at $o$ is obtained by identifying geodesic germs
at zero distance for the pseudometric
$\lim_{t\downarrow0}d(\gamma(t),\eta(t))/t$ and completing
\cite[Chapter II.3]{BH}. The tangent cone at any point of the extension carries compatible logarithmic values,
jointly convex and homogeneous under simultaneous dilations
\cite[Lemma~5.2 and Appendix~A.1]{AMVW}. For geodesic germs starting at the point,
their tangent value is the limit of their value at time $t$ divided
by $t$ as $t\downarrow0$. The construction extends to the completed
cone. Writing $\log_o z$ for the initial velocity of the segment
from $o$ to $z$ traversed in unit time, joint convexity gives
$\delta^{\rm tan}(\log_o A)\le\delta(A)$, with the logarithm applied
to every member of $A$. We call the cone point the \emph{root} and denote it by $0$.
A complete CAT(0) metric cone with such compatible,
convex and homogeneous values is a \emph{spectral cone}. For unit
directions $X,U$ put $[X,U]=\cos\angle(X,U)$, so
$d(rX,sU)^2=r^2+s^2-2rs[X,U]$. We extend $[\cdot,\cdot]$ by radial scaling. Two rays with angle less than
$\pi$ span a Euclidean sector \cite[II.3]{BH}.

\begin{definition}\label{def:stat}
A weight vector $\lambda=(\lambda_0,\lambda_1,\lambda_2)$ with
$\lambda_i>0$ and $\sum_i\lambda_i=1$ is \emph{stationary} for
three unit rays $X_i$ if
\begin{equation}\label{eq:stationary}
                 \sum_i\lambda_i[X_i,U]\le0
                 \quad\text{for every unit direction }U.
\end{equation}
\end{definition}
Indeed, the weighted sum of squared distances from $tU$ to the unit
tips is $1+t^2-2t\sum_i\lambda_i[X_i,U]$, so stationarity is
equivalent to the root minimizing this sum. The definition applies to
any finite list of unit rays. For three rays, testing $U=X_i$ gives
$\lambda_i\le1/2$. Thus there are planar
unit vectors $w_i$ with $\sum_i\lambda_i w_i=0$, unique up to
orthogonal transformations. Their pairwise angles $\beta_{ij}$
are at most the actual angles $\theta_{ij}=\angle(X_i,X_j)$. Indeed, in the
sector of two nonopposite rays test the direction of the vector sum
of $\lambda_i X_i$ and $\lambda_j X_j$. Its length is at most the
remaining weight by \eqref{eq:stationary}. The cosine law proves the
claim, which is immediate for opposite rays.

\begin{theorem}[Stationary comparison]\label{thm:stat}
For every stationary triple in a spectral cone over an algebraically
closed field and all $r_i\ge0$,
\[
 F_X(r):=\delta(\{0,r_0X_0,r_1X_1,r_2X_2\})
 \ \ge\ P_\lambda(r):=\tfrac12\sum_{i<j}|r_i w_i-r_j w_j|.
\]
\end{theorem}

For $i<j$, monotonicity of $\delta$ and angle comparison give $F_X(r)\ge d(r_iX_i,r_jX_j)\ge |r_iw_i-r_jw_j|$.
Taking the maximum gives only the longest side of the planar triangle.
Half its perimeter is strictly larger whenever the triangle is
nondegenerate. For an equilateral triangle of side one, the two bounds
are $1$ and $3/2$, respectively.

The balancing angles satisfy
\begin{equation}\label{eq:gram}
 \cos\beta_{ij}=w_i\cdot w_j
   =\frac{\lambda_k^2-\lambda_i^2-\lambda_j^2}{2\lambda_i\lambda_j},
 \qquad \{i,j,k\}=\{0,1,2\}.
\end{equation}
For equal weights they are $120^\circ$. We need unequal weights
even for the cubic problem, since a second passage to a tangent cone
can change them.

\subsection{Deduction for all formats}\label{sec:deduction}
The following descent argument allows us to work over an algebraically
closed field for the upper bound \cite[Lemma~2.7]{AMVW}. Fix $m$
and a rank-$R$ decomposition of $T^{\boxtimes m}$ over $\overline K$.
Its coefficients generate a finite extension $L/K$, say of degree $d$.
Take the $\ell$th power and apply a $K$-linear map $L\to K$ fixing
one to every entry. This fixes $T^{\boxtimes m\ell}$. Expanding the
first two vectors of each summand in a basis of $L/K$ and absorbing
the basis products and the map in the third gives
$\rk_K(T^{\boxtimes m\ell})\le d^2R^\ell$.
Take $(m\ell)$th roots, let $\ell\to\infty$ with $m$ fixed, then
infimize over $m$ and the decompositions. Thus
$\arank_K(T)=\arank_{\overline K}(T)$.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:rect}
assuming Theorem~\ref{thm:stat}]
It suffices to prove Theorem~\ref{thm:rect}, since the equilateral
triangle of side one has circumradius $1/\sqrt3$.
Write $(d_0,d_1,d_2)=(a,b,c)$, with indices modulo three.
For $n_i=\lfloor n^{d_i}\rfloor$ take the first flattening to be a
rectangular identity matrix. Its rank $\min(n_0,n_1 n_2)$ bounds
asymptotic rank from below by multiplicativity on powers, giving
a lower limit of at least $\min(a,b+c)$. If $a\ge b+c$, expansion
in the last two factors gives the matching upper bound.

Assume $a<b+c$ and first take rational $d_i$. Choose vertices
$p_i\in\R^2$ with $|p_i-p_{i-1}|=d_i$ and put the center of their
smallest enclosing disk at the origin. Let $R$ be its radius.
The unit vectors $w_i=(p_i-p_{i-1})/d_i$ balance with weights $d_i$.
For any $x_i,y\in\R^2$, summation by parts gives
\begin{equation}\label{eq:dualtriangle}
 \sum_i d_i w_i\cdot(x_i-y)=\sum_i p_i\cdot(x_i-x_{i+1}).
\end{equation}
This identity also underlies Liu's reciprocity for weighted Fermat
points \cite[Lemma~3.2]{Liu}. For the upper bound we prescribe the
directions of the $x_i$. For sharpness we prescribe the directions
of their differences (Figure~\ref{fig:dual}).

\smallskip\noindent\textit{Upper bound.}
Fix $T\ne0$ in the given format and a spectral point $\phi$ over
$\overline K$. Extend its three positions $a_i$ to a complete geodesic
$\cat$ spectral space as above, with $\delta(\{a_0,a_1,a_2\})=1$.
In this space take $o$ minimizing $\sum_i d_i d(o,a_i)$
\cite[Lemma~3.5]{AMVW}, clearing denominators. It lies in the closed
convex hull by metric projection. Put $\rho_i=d(o,a_i)$.
Adjoin $o$ for free and take the tangent there. The contraction bound gives
\[
  \delta(\{0,\log_o a_0,\log_o a_1,\log_o a_2\})\le1,
\]
where the price is taken in the tangent cone.

Set $x_i=\rho_iw_i$. We claim $\tfrac12\sum_i|x_i-x_{i+1}|\le1$.
When the $\rho_i$ are positive, first variation gives stationarity of
the unit tangent directions $X_i$ at weights
$\lambda_i=d_i/\sum_j d_j$, so Theorem~\ref{thm:stat} applies.
Indeed, the derivative of $d(\cdot,a_i)$ along $U$ is $-[X_i,U]$
\cite[II.3]{BH}, and the inequality extends from germs by continuity.
If $\rho_i=0$ and $\rho_j,\rho_k>0$, first variation gives
$d_j[X_j,U]+d_k[X_k,U]\le d_i$ for every unit $U$. The sector
argument above gives $\angle(X_j,X_k)\ge\beta_{jk}$. The tangent
list has price equal to half its perimeter by Lemma~\ref{lem:pair}
below, proving the claim also in this case. With at most one positive
radius the claim follows from the distance formula.

By \eqref{eq:star} and \eqref{eq:dualtriangle} with $y=0$,
\[
 \log_n\phi(T)\le \sum_i d_i \rho_i
       \le R\sum_i|x_i-x_{i+1}|\le 2R .
\]
Maximize over spectral points. For a right or obtuse triangle $2R=a$,
so the flattening bound is sharp.

\begin{figure}[hbt]
\centering
\begin{tikzpicture}[every node/.style={text=black},font=\small,line cap=round,line join=round,>=stealth]
 \begin{scope}[scale=1.39]
 \coordinate (P0) at (-.6,.8);
 \coordinate (P1) at (-.384615,-.923077);
 \coordinate (P2) at (1,0);
 \draw[ink!55] (0,0) circle (1);
 \draw[ink,line width=.8pt] (P2)--node[above right=-1pt]{$d_0$}
    (P0)--node[left]{$d_1$}(P1)--node[below right=-1pt]{$d_2$}(P2);
 \foreach \i in {0,1,2}{\draw[mediumgray,->,line width=.95pt] (0,0)--(P\i);}
 \fill[ink] (0,0) circle(1.05pt) node[left=1pt]{$0$};
 \node[above left] at (P0){$p_0$};
 \node[below left] at (P1){$p_1$};
 \node[right] at (P2){$p_2$};
 \end{scope}
 \begin{scope}[xshift=6.1cm,scale=.215]
 \coordinate (X0) at (-7,5);
 \coordinate (X1) at (2,-7);
 \coordinate (X2) at (7,5);
 \draw[mediumgray,line width=.95pt,->] (X1)--node[left=3pt]{$t_0p_0$}(X0);
 \draw[mediumgray,line width=.95pt,->] (X2)--node[right=2pt]{$t_1p_1$}(X1);
 \draw[mediumgray,line width=.95pt,->] (X0)--node[above]{$t_2p_2$}(X2);
 \node[above left] at (X0){$x_0$};
 \node[below] at (X1){$x_1$};
 \node[above right] at (X2){$x_2$};
 \end{scope}
\end{tikzpicture}
\caption{An acute triangle of logarithmic side lengths and a placement
realizing the lower bound. The directed sides on the right are positive
multiples of the corresponding radii on the left.}
\label{fig:dual}
\end{figure}

\smallskip\noindent\textit{Lower bound.}
For an acute triangle $2R=abc/(2\operatorname{Area}(a,b,c))$. The circumcenter is
interior, so there are $t_i>0$ with $\sum_i t_i p_i=0$.
This time choose $x_i$ by $x_i-x_{i+1}=t_i p_i$
(Figure~\ref{fig:dual}). Now \eqref{eq:dualtriangle} gives, for all $y$,
\[
 \sum_i d_i|x_i-y|\ge\sum_i d_i w_i\cdot(x_i-y)
       =R\sum_i|x_i-x_{i+1}|.
\]
Over every field the Euclidean plane admits compatible spectral
values \cite{OE}. Let $\phi$ be the normalized spectral point on
the $x_i$. Choose a positive integer $q$ with all $qd_i$ integral.
Apply the format formula in the plane itself, grouping $qd_i$ copies
at $x_i$ \cite[Lemma~3.5 and Theorem~3.6]{AMVW}
(see also \cite[Theorem 3.23]{Zhou}). This gives
\[
 \sup_{\ell,T}\frac{\log_2\phi(T)}{q\ell}
  =\frac{\min_{y\in\R^2}\sum_i d_i|x_i-y|}{\tfrac12\sum_i|x_i-x_{i+1}|}
  \ge 2R ,
\]
where $\ell$ ranges over positive integers and $T$ over nonzero
tensors of dimensions $2^{q\ell d_i}$ in factor $i$. Since $\phi(T)\le\arank_K(T)$,
we obtain exponents arbitrarily close to $2R$. To get the lower
limit at \emph{every} scale, fix such a tensor at $n_*=2^{q\ell}$
and put $k=\lfloor\log_{n_*} n\rfloor$. The power $T^{\boxtimes k}$
fits at scale $n$ and has asymptotic rank $\arank_K(T)^k$ by
the defining limit. As $k/\log_{n_*}n\to1$, the lower limit
is at least $\log_{n_*}\arank_K(T)$. Finally approach
real weights by rationals from above and below, using monotonicity in
the dimensions and continuity of the formula across both boundaries.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:disk}]
If $u^2+v^2\le1$, the largest local rank is $D$ and the estimate
preceding the corollary gives $\arank_K(T)=D$.
Otherwise $1,u,v$ form an acute triangle, so its circumdiameter
$U(1,u,v)$ exceeds its longest side, of length one. Moreover,
$U(1,u,v)\le u+v$ by the triangle case of Theorem~\ref{thm:rect}.
Fix $0<\eta<U(1,u,v)-1$.
By \eqref{eq:rectsharp}, for every sufficiently large $D$ there is
a tensor of asymptotic rank greater than $D^{1+\eta}$ in the format
\[
 (n_0,n_1,n_2)=(D,\lfloor D^u\rfloor,\lfloor D^v\rfloor).
\]
Here we may pad smaller tensors with zeros. The strict triangle
inequalities give $n_i\le n_jn_k$ for each permutation once $D$ is large.

To make the $i$th local rank full, change basis in factor $i$ so that
the nonzero slices are independent, then fill the zero slices to obtain
$n_i$ independent matrices. Projection recovers the original tensor,
so neither asymptotic rank nor any local rank decreases. Repeating for
all three factors gives the required tensor over $K$.

Full local rank is an open condition by minors, and
$\{\arank_K(T)>D^{1+\eta}\}$ is Zariski open by
\cite[Theorem~1.2 of the preprint]{CHNVZ}. Their nonempty intersection
is dense over an infinite field.
\end{proof}

\section{Polynomial multiplication and the gain inequality}\label{sec:gain}

From here through Section~\ref{sec:radial} we work over an algebraically closed field.
Fix unit rays in a spectral cone. On one of them, called the \emph{pivot}, vary the
radius $t$. Call the remaining points \emph{spectators} and write $1/a_i$ for their
radii. Let $F_X(t,1/a)$ be the price of this list together with the origin. Here $1/a$
denotes the coordinatewise reciprocal, and we abbreviate $F_X$ to $F$. For positive
$a$ and $p$ define the gain and the right slope by
\[
 G(a,p)=F(1/p,1/a)-F(0,1/a),\qquad
 \psi(a)=\left.\partial_{t+}F(t,1/a)\right|_{t=1}.
\]
Each radial price function is convex. It is nondecreasing by free insertion on segments
and has slopes in $[0,1]$ by transport.

\begin{prop}[Gain inequality]\label{prop:gain}
For finite sets $A,B$ in the cone with $A\cap B\ne\varnothing$,
\[
 \delta(A\cup B)+\delta(A\cap B)\le \delta(A)+\delta(B).
\]
The functions $\psi^{-1/2}$ and $1/G$ are convex in their displayed arguments, with value
$+\infty$ at zeros of $\psi$ and $G$, respectively. In particular the gain has convex
upper level sets in the inverse spectator radii.
\end{prop}

Zhou \cite[Lemma~3.7]{Zhou} proved the first inequality by copying.
We derive both assertions using the continuum profile and radial
contraction of \cite[{\normalfont\texttt{build/contact.tex}}]{OM}
and \cite[Section~6]{AMVW}. We charge a fee per unit of input width.
Exchanging widths between two polynomial multiplications recovers the
geometric price. A filtration by vanishing order then bounds the
change in an optimal width when its fee increases.

\subsection{Polynomial widths}\label{sec:widths}
Place inputs indexed by $I$ at $Z_i$ and the output at $o$. Write
$D=D_I=\delta(o,Z)$ for the rate of this list. A diagonal of size
$q$ costs $D\log q$. At $D>0$, $\exp(H/D)$ adds on full direct sums and is subadditive on ordinary sums by
folding the blocks together. This holds also at repeated positions, since after grouping
factors the unused mixed blocks can be deleted. At $D=0$ all positions coincide and
nonzero tensors cost zero.

For integer lengths $L_i\ge1$ let $M(L)$ multiply univariate polynomials of degrees $<L_i$. Its tensor is
\[
 M(L)=\sum_{0\le z_i<L_i}\left(\bigotimes_{i\in I}e_{z_i}^*\right)\otimes e_{\sum_i z_i}.
\]
Whenever the input indices $z_i$ add to the output index, take rational affine forms
$\ell_i$ whose linear part is the same at every input for this cut. Delete ties
$\ell_i(z_i)=0$. Give the inputs weights $|\ell_i(z_i)|$ and the output weight
$-|\sum_i\ell_i(z_i)|$, well defined by the output index. Total weight is nonnegative and
vanishes exactly for matching signs. Add weights for several cuts. The terms of weight
zero form a direct sum over common sign patterns, each readable at every input and at the
output.

Keeping weight zero cannot increase $H$, by the interpolation argument of Bini
\cite{Bini}. Clear denominators and scale basis vectors by the indicated powers of an
indeterminate. In the $m$th tensor power interpolate the constant coefficient from $O(m)$
nonzero evaluations over the infinite field. The overhead per copy is $O(D\log(m)/m)$.

For $D>0$ and positive widths $x$ define the profile
\[
 \PP_I(x)=\lim_{N\to\infty}\big[H(M(\lfloor Nx\rfloor))-D\log N\big]
 =\sup_{\substack{s>0\\1\le L_i\le sx_i}}
       \big[H(M(L))-D\log s\big].
\]
Vector inequalities, floors and division are coordinatewise. Evaluation and interpolation
at $\sum_i L_i$ distinct points bound the supremum by $D\log\sum_i x_i$. The supremum
dominates each term of the sequence. Conversely, for each competitor take $k=\lfloor
N/s\rfloor$ and shorten the inputs to $kL_i$. Cuts at $jL_i-1/2$, $1\le j<k$, give $k$
copies of $M(L)$, proving the lower limit.

Monotonicity and $\PP_I(cx)=\PP_I(x)+D\log c$ imply continuity by comparison with scalar
multiples. Thus the same limit holds for $L/N\to x>0$. Extend to $x\ge0$ by decreasing
limits from $x+\eta\mathbf{1}$, where $\mathbf{1}$ is the vector of ones. This gives an
upper semicontinuous function, possibly $-\infty$. At $D=0$, including the empty list,
put $\PP_I=0$.

\subsection{Exchanging widths}
Let $S_N(r)$ multiply homogeneous forms of degrees $r_i$ in $N+1$ variables. Partial sums
of the first $N$ exponents identify input monomials with weakly increasing integer
vectors in $[0,r_i]^N$, preserving addition. For $k\ge N$,
\[
 \begin{aligned}
 H(S_N(kL))&\ge N H(M(L))+D\log\tbinom{k}{N},\\
 H(S_N(r))&\le N H(M(r+N\mathbf{1}))-D\log(N!).
 \end{aligned}
\]
First cut each coordinate into $k$ blocks of length $L_i$, discarding the last point
$kL_i$. Match strictly increasing block indices. Each pattern gives $N$ independent
multiplications $M(L)$. For the second bound start with $N$ copies of $M(r+N\mathbf{1})$
and cut by signs of coordinate differences. In each strict order sort the coordinates and
subtract $(0,\ldots,N-1)$ at each input and the sum of these shifts at the output. Each
of the $N!$ orders gives $S_N(r)$.

Consequently, if $r/N^3\to x>0$, then
\[
 N^{-1}H(S_N(r))-D c_N\longrightarrow \PP_I(x),\qquad
 c_N=3\log N-N^{-1}\log(N!).
\]
For the lower bound take $k=N^2$, $L=\lfloor r/k\rfloor$, restricting to $kL$ by
multiplying inputs by fixed monomials. Then $L/N\to x$ and the remaining error is
$(D/N)\sum_{j=0}^{N-1}\log(1-j/N^2)=o(1)$. The centered upper bound is at most
$\PP_I((r+N\mathbf{1})/N^3)$, so the upper limit inequality holds even at zero coordinates.

\begin{lemma}[Exchange]
Write $CJ$ for the concatenation of disjoint input lists $C,J$. For nonnegative widths
$x,y$ on $C$ and $w$ on $J$, there is $0\le z\le x$ with $\sum_i z_i\le\sum_j w_j$ such
that
\begin{equation}\label{exchange}
 \PP_C(x)+\PP_{CJ}(y,w)\le \PP_{CJ}(x-z,w)+\PP_C(y+z).
\end{equation}
\end{lemma}
\begin{proof}
Start with positive widths and degrees given by the floors of $N^3$ times these widths.
Use variables $u,v$ for the two multiplications on the left, with total degrees $U,V$.
Write $q$ for the part of $V$ on $J$. At each common input combine forms $A_i(u),B_i(v)$
into $A_i(u-v)B_i(v)$ and feed the extra forms $C_j$ in variables $u$. After
multiplication replace $u$ by $u+v$ at the output and project to bidegree $(U,V)$. This
restores the common forms and selects $\prod_j C_j(v)$ with coefficient one.

Expand the common inputs by bidegree before multiplying. If $j_i$ degrees move from $u$
to $v$ at input $i$, the intermediate $v$-degree is $V-q+\sum_i j_i$ and cannot decrease
under the last substitution. Hence only $\sum_i j_i\le q$ survives. For each such choice
the two multiplications are on $CJ$ in $u$ and $C$ in $v$, at the transferred degrees.
The input and output operations are local linear maps on the grouped factors.

Folding the polynomially many choices costs $O(\log N)$ above the largest price. Divide
by $N$ and cancel the common centering $(D_C+D_{CJ})c_N$. Take a subsequence for a
maximizing choice with $j/N^3\to z$ and apply the upper limit inequalities. Approximation
from above, compactness of the transfers and upper semicontinuity give the result on the
closed orthant.
\end{proof}

\subsection{Optimal widths and geometric prices}
For positive fees $f$ define the pressure
$\QQ_I(f)=D_I+\max_{x\ge0}(\PP_I(x)-f\cdot x)$. Optimizing first over scale
forces $f\cdot x=D_I$, and upper semicontinuity gives attainment on this compact slice.
At $D_I=0$ take $x=0$. If $x,(y,w)$ maximize on $C,CJ$ at the same fees on $C$, both
widths on the right of \eqref{exchange} also maximize, since the total payment is
unchanged. We omit the list subscript when it is clear.

For a full optimizer $u$ write $\mu(C)=\sum_{i\in C} f_i u_i$. Matching to a
nonempty proper subset $C$ gives
\[
 0\le D_C-\mu(C)=f_C\cdot z
       \le\frac{\max_{i\in C} f_i}{\min_{j\notin C} f_j}\mu(C^c).
\]
Choose any shared point of two lists as output. Calling their remaining inputs $A,B$,
give $A\cap B$ fee one and the other inputs fee $R$. Then
\[
 D_A+D_B\ge\mu(A)+\mu(B)=D_{A\cup B}+\mu(A\cap B).
\]
The last payment tends to $D_{A\cap B}$ as $R\to\infty$ by the subset bound, with empty
and full intersections immediate. This proves the submodularity assertion of
Proposition~\ref{prop:gain}. In particular insertion
costs decrease on enlarging a nonempty list.

Now take the origin as output. Inserting a mark at $\lambda Z_i$ with fee $\lambda f_i$,
$0<\lambda\le1$, preserves $\QQ$. Indeed, for fixed positive widths the profile is convex
in $\lambda$ by joint spectral convexity, since free segment insertion keeps the
centering rate constant. At the origin the added multiplication is local at the output.
At $Z_i$ the two widths merge by addition. This is exact since multiplying two
polynomials of lengths $l,l'$ gives a surjective linear map from the tensor product onto
the space of length $l+l'-1$, with a linear right inverse. Subtract the fees and
interpolate the two upper bounds, then pass to boundary widths. Conversely, restricting
the extra polynomial to one shows that every old optimizer extends by zero width.

Insert a whole contracted list $(\lambda_i Z_i)$ with fees $\lambda_i f_i$. Match an
optimizer $x$ on this list alone to the extended optimizer $(0,u)$. Then $z=x$ in
\eqref{exchange}, by $z\le x$ and equality of payments. Hence $\sum x_i\le\sum u_i$.
Contract to $cZ/f$ at constant fee $c=\min_i f_i$, then contract in the reverse direction
from $cZ/f$ at $c=\max_i f_i$. At either constant fee the total width is
$\delta(0,cZ/f)/c$. Thus for $f(v)=(1-v)\mathbf{1}+vf$,
\begin{equation}\label{eq:fee}
 \sum_i u_i=\delta(0,Z/f),\qquad
 \QQ(f)-\QQ(\mathbf{1})=\int_0^1\frac{\delta(0,Z/f(v))-D}{v}\,dv .
\end{equation}
Indeed, every optimizer at $f(v)$ gives a supporting slope $-(f-\mathbf{1})\cdot u$ of
the convex function $\QQ(f(v))$. By the two identities for total width and payment this
slope equals the integrand for $v>0$. It is continuous there and bounded near zero by
transport. Squeeze secants between endpoint slopes and integrate.

This also gives lattice submodularity of the pressure. Write
$\wedge,\vee$ for coordinatewise minimum and maximum. For two lists
of radii on the same rays, freely add the shorter marks to both lists.
Submodularity of $\delta$ then gives submodularity in the radii.
Taking reciprocals interchanges minimum and maximum, so integrating
in \eqref{eq:fee} gives
$\QQ(f\wedge f')+\QQ(f\vee f')\le\QQ(f)+\QQ(f')$.

\subsection{An ordered segment of widths}
Single out a pivot whose deletion lowers the rate from $D$ to
$D_0>0$. Put $g=D-D_0$, $\alpha=D_0/D$ and $W=\exp(\PP/D)$
for the full profile. Fix a positive vector $v$ of old widths. In \eqref{exchange} use old widths
$sv$ and full widths $(rv,1)$, with $r,s>0$. Since $z_i\le1$,
monotonicity of the full profile and homogeneity of the old one give
\[
 A(r):=\PP(rv,1)-D_0\log r
       \le A(s)+D_0\log(1+1/(r\min_i v_i)).
\]
Fixing $r$ bounds $A(s)$ from below. Taking the infimum over $s$
then gives $A(r)\to\inf A$ as $r\to\infty$.

We claim that $L(y)=W(y,1)^{1/\alpha}=\exp(\PP(y,1)/D_0)$ is concave on
segments with coordinatewise ordered endpoints. We will need only these segments. The key inequality, for $0=U_0<\cdots<U_m=w<b$, is
\begin{equation}\label{jet}
 W(b)W(w)\ge\sum_{j=1}^m W(U_j-U_{j-1})W(b+w-2U_j).
\end{equation}
We use the vanishing-order filtration of \cite[Section~4]{OU}.
A related two-step degeneration for a shared input uses a subspace
and its quotient \cite[Lemma~3.6]{ABZ}. Here we match all the
intervals of grades simultaneously.

Tensor two multiplications of lengths $n_i=\lfloor Nb_i\rfloor$, $c_i=\lfloor
Nw_i\rfloor$. Filter each bivariate input by vanishing order on $Y=X$. At grade $0\le
k<c_i$ take
\[
 X^p Y^{d-p}(Y-X)^k,\qquad 0\le d<n_i+c_i-1-2k ,
\]
choosing one $0\le p<n_i-k$ with $0\le d-p<c_i-k$ for each $d$. These form a basis, since
the leading terms $X^dZ^k$ at $Y=X+Z$ are distinct and the counts sum to $n_i c_i$. Use
the analogous output basis with lengths $1+\sum(n_i-1)$ and $1+\sum(c_i-1)$. Weight
inputs by minus their grade and the output by its grade. Keeping weight zero multiplies
leading terms, adding grades and degrees separately. The output length at grade $\sum
k_i$ is exactly $1+\sum_i(n_i+c_i-2-2k_i)$.

As in Section~\ref{sec:widths}, cut the grades of input $i$ at $\lfloor N(U_j)_i\rfloor-1/2$ and match the blocks. Within
each block shorten the leading coefficient spaces at each input to
their least length in that block. The output length just computed
accommodates the resulting product. Shifting each interval of grades
to start at zero also shifts the output by the sum of the left endpoints. The
two independent multiplications now have lengths which, divided by $N$, tend to
$U_j-U_{j-1}$ and $b+w-2U_j$. Add the blocks as a direct sum and pass to the limit to
obtain \eqref{jet}.

Take $b=(y,1)$ and increments $(hv/m,t\rho_j)$ with $0<hv<y$, $\rho_j>0$,
$\sum_j\rho_j=1$. By homogeneity
$\PP(rv,s)=D_0\log r+g\log s+A(r/s)$, so as $t\downarrow0$,
\[
 \frac{W(hv/m,t\rho_j)}{W(hv,t)}
 \longrightarrow m^{-\alpha}\rho_j^{1-\alpha}.
\]
Here $w=(hv,t)$ is the sum of the increments.
Choose $\rho_j$ proportional to $L(y+h(1-2j/m)v)$. Dividing \eqref{jet} by
$W(w)$, taking the limit and raising to $1/\alpha$ gives
\[
 L(y)\ge m^{-1}\sum_{j=1}^m L(y+h(1-2j/m)v).
\]
As $m\to\infty$ this bounds the centered integral mean. Subtract a chord on an ordered
segment. A negative interior minimum would propagate to each small centered interval and
hence to both endpoints by continuity. This proves concavity. Allow zero components of
$v$ by continuity, then boundary endpoints by a common positive shift and decreasing
limits.

\subsection{How a width varies with its fee}
Fix the old fees $a$ and consider pivot fees $b_0<b_1$. Optimal pivot
widths $u_i$ satisfy $b_i u_i\ge g$ by the subset bound. We show that,
for these widths, we can choose optimizers $(x_i,u_i)$ with
$x_0\le x_1$ and $u_0\ge u_1$.

Let $C$ consist of the old inputs and the expensive pivot, and let $J$
be a duplicate pivot at the cheaper fee $b_0$. Merging the two inputs
shows that every optimizer on $CJ$ assigns zero width to the expensive
pivot. Thus, given optimizers $(x_0,u_0)$ and $(\widehat x_1,u_1)$
at the two fees, we can apply \eqref{exchange} with
\[
 x=(\widehat x_1,u_1),\qquad y=(x_0,0),\qquad w=u_0 .
\]
Since $(x-z,w)$ also optimizes on $CJ$, we have
$u_1=z_{\rm pivot}\le\sum_i z_i\le u_0$. The new optimizer
$y+z=(x_0+z_{\rm old},u_1)$ on $C$ gives $x_1=x_0+z_{\rm old}\ge x_0$.

Now $x_0/u_0\le x_1/u_1$. On the segment joining these optimizers the function
\[
 B(x,u)=\PP(x,u)-a\cdot x-g\log u
        =D_0\log\big[uL(x/u)\big]-a\cdot x
\]
is concave, since $uL(x/u)$ is the perspective of $L$ on the ordered
chord. In fact, the ratios along the segment interpolate the endpoint
ratios with weights proportional to the corresponding contributions
to $u$. At either endpoint, with $B_i=B(x_i,u_i)$, optimality gives
$B-B_i\le b_i(u-u_i)-g\log(u/u_i)$.
If $u_0>u_1$, taking the two endpoint limits bounds the chord slope in $u$ between
$b_0-g/u_0$ and $b_1-g/u_1$. Hence, also for equal widths,
\begin{equation}\label{eq:width}
 g(1/u_1-1/u_0)\le b_1-b_0.
\end{equation}

\subsection{The endpoint slope}
Along a segment $a_v=(1-v)a_0+va_1>0$ put $F_v(t)=F(t,1/a_v)$. Fix $h>0$ and set
\[
 g_v=F_v(1+h)-F_v(1),\qquad
 k(v)=h(1+h)F'_v((1+h)-),\qquad M=\int_0^1 k(v)\,dv .
\]
We claim $M^2\ge g_0 k(1)\ge(1+h)g_0g_1$. Assume $g_0>0$. In \eqref{eq:fee} give the
spectators radii $1/a_0$ and fees $a_1/a_0$. Take two pivot marks at radii $1,1+h$ and
fees $1/(1+h),1+hd$ with $d\ge0$. Deleting the longer mark lowers the original rate by
$g_0$, leaving rate at least one. After division by the interpolated fees, only the
farther pivot mark matters, by free insertion. Its radius is
\[
 r_d(v)=\max\left\{\frac1{1-hv/(1+h)},\frac{1+h}{1+hdv}\right\},
\]
with the second term winning for $v<c_d=1/(1+d)$. In particular, the integrand in \eqref{eq:fee} becomes
$[F_v(r_d(v))-F_0(1+h)]/v$. Let $\QQ(d)$ denote the optimum and $u_d$ the width of the
longer original mark. For $d>0$,
\[
 0<hu_d\le -\QQ'_-(d)\le\int_0^{c_d} k(v)\,dv
 \le M=-\QQ'_+(0)\le hu_0.
\]
Indeed $-hu_d$ supports $\QQ$ at $d$. For $0<v<c_d$ the active radius is strictly below
$1+h$, so its right radial slope is bounded by the left slope at $1+h$. Its speed in $d$,
divided by $v$, is $h(1+h)/(1+hdv)^2$. At $d=0$ the right derivative in $d$ uses
precisely the left radial slope. Transport permits differentiation under the integral,
since the crossing has measure zero.

Put $K_d=\int_0^{c_d}k(v)\,dv$. Since $0<hu_d\le K_d\le M\le hu_0$,
taking reciprocals and applying \eqref{eq:width} gives
\[
 \frac{\int_{c_d}^1 k(v)\,dv}{M^2}
 =\frac{M-K_d}{M^2}\le\frac{M-K_d}{M K_d}
 \le \frac1{hu_d}-\frac1{hu_0}\le\frac d{g_0}.
\]
Divide by $d$ and let $d\downarrow0$. As a supremum of continuous backward secants, $k$
is lower semicontinuous. Since $(1-c_d)/d\to1$, this gives $M^2\ge g_0k(1)$ as claimed,
the second inequality following from convexity. Divide the claim by $h^2$ and let
$h\downarrow0$. The left slope at $1+h$ converges to the right slope at one. Bounded
convergence gives
\[
 \int_0^1\psi(a_v)\,dv\ge\sqrt{\psi(a_0)\psi(a_1)} .
\]
The right slope is upper semicontinuous as an infimum of continuous secants. Interpolate
positive endpoint values by a function with affine inverse square root. On every
subinterval its mean is the geometric mean of its endpoint values. A component where
$\psi$ lies strictly below it contradicts the displayed estimate on the closure of that
component. Thus $\psi^{-1/2}$ is convex.

We finish with a one-dimensional form of the
Borell--Brascamp--Lieb inequality \cite{Borell,BL}. Put $\Phi(a,s)=s\psi(a/s)^{-1/2}$ for $s>0$. This perspective is jointly convex.
By homogeneity $\psi(a/s)$ is the right radial slope at $1/s$ with spectators fixed at
$1/a$. Hence $\Phi$ is nondecreasing in $s$ and $G(a,p)=\int_p^\infty
\Phi(a,s)^{-2}\,ds$. For positive endpoint gains put $c_i=\Phi(a_i,p_i)$, finite by
monotonicity. Interpolate $a_i,p_i,c_i$ linearly with parameter $\theta$. For $t\ge1$ the
intervals $\{s\ge p_i:\Phi(a_i,s)\le c_i t\}$ contain $p_i$. By convexity the middle set
contains the interpolated interval. Integrate the resulting length inequality against
$2t^{-3}\,dt$ from one to infinity. The inner integral is $\min(1,c^2/\Phi^2)$, equal to
$c^2/\Phi^2$ at the endpoints. Thus, writing $G_i=G(a_i,p_i)$,
\[
 c_\theta^2G_\theta\ge(1-\theta)c_0^2G_0+\theta c_1^2G_1
 \ge \frac{c_\theta^2}{(1-\theta)/G_0+\theta/G_1}
\]
by Cauchy--Schwarz. This proves Proposition~\ref{prop:gain}.

\section{Tangent maps and finite sign cells}\label{sec:transfer}

Each tangent adds a Euclidean coordinate. We use sign tests to
partition the Gaussian directions in these coordinates and transfer
Proposition~\ref{prop:gain} to each part of the partition.

\subsection{Splitting off a line}
Work in a spectral cone $E\times Y$, where $E$ is Euclidean of dimension $d\ge0$ and $Y$
is a complete CAT(0) cone. Write $P+Y_i=(P,Y_i)$ for the point with horizontal coordinate $P\in
E$ and transverse coordinate $Y_i\in Y$.
We identify each factor with its copy through the root. Thus adding
a horizontal vector always means translation in $E$. Common horizontal translations
preserve $\delta$. Indeed, along a line of translations the price is convex and bounded
above by the cost of moving all points to a common point translated along the same line.

Let $\Sigma$ be the space of unit directions of $Y$ with its angular metric. At a unit
$U\in Y$ the tangent to the product is
\[
 E\times\R\times T_U\Sigma .
\]
As in \cite[Section 7]{AMVW}, at radius one, the cone distance formula splits squared speed into the sum of squared
radial and angular speeds. An angular germ and a radial speed can be realized together in
the corresponding planar sector. Completion gives the product above, with a complete
CAT(0) cone as last factor, possibly a point \cite[II.3]{BH}, \cite[Theorem~2.61 of the preprint]{KK}.
The whole tangent carries compatible prices by \cite[Lemma~5.2]{AMVW}.

The logarithm at $U$ takes the origin to $-1$ on the new axis. Translate by one on that
axis to fix the origin, and call the resulting map $\mathcal L$ a \emph{tangent comparison at $U$}, or \emph{return} for short.
In the sector of $U$ and a unit $Y_i$ it has the form
\[
 \mathcal L(P+tY_i)=(P,tv_i,ta_iY_i'),\qquad
 v_i=[U,Y_i],\quad a_i=\sqrt{1-v_i^2},\quad t\ge0 .
\]
Here $Y_i'$ is the unit initial direction of the shortest arc from $U$ to $Y_i$ in $\Sigma$ if
$a_i>0$. In the two collinear cases the last component vanishes. Joint convexity under
contraction to $U$ and the tangent limit give $\delta(X)\ge\delta^{\rm tan}(\mathcal L
X)$ for every finite list $X$.

\begin{lemma}[Two rays]\label{lem:pair}
The price of a triangle in a spectral cone with one vertex at the root is half its perimeter.
\end{lemma}
\begin{proof}
Return along the first nonzero transverse component, then along the remaining one if
necessary. The sector formula preserves all three distances. The price of the resulting
flat triangle is half its perimeter, which also bounds the original price from above.
\end{proof}

\topic{Restoring stationarity}
Given nonstationary positive weights $\nu_i$ of sum one on three unit rays $Y_i$, we
choose $U$ as follows. Completeness and strong convexity give a unique minimizer
\cite{Sturm} of $\sum_i\nu_i d(y,Y_i)^2$, called the \emph{barycenter}.
Minimizing along each ray shows it is $\Delta U$ with
\[
 \Delta=\sum_i\nu_i v_i=\max_{|Z|=1}\sum_i\nu_i[Z,Y_i]>0.
\]
At $\Delta U$ the same sectors give $\log_{\Delta U}Y_i=(v_i-\Delta,a_iY_i')$ in the tangent of
$Y$, with angular speeds multiplied by $\Delta$. First variation in each unit transverse
direction $Z'$ gives $\sum_{i:a_i>0}\nu_i a_i[Y_i',Z']\le0$, first on germs and then by
continuity. Thus the surviving directions are stationary with weights proportional to
$\nu_i a_i$. Testing the survivors themselves rules out a single survivor and forces two
survivors to be opposite with equal weights.

\subsection{The cost of a small insertion}
Commas denote adjoining points or lists. For $S\ne\varnothing$ and $0\in X$ put
\[
 I(S;Q)=\delta(S,Q)-\delta(S),\qquad
 J_X(Q)=\lim_{L\to\infty}I(LX;Q)
       =\left.\frac{d}{dh}\right|_{0+}\delta(X,hQ).
\]
The cost $I$ decreases weakly when the old convex hull grows, by free insertion and
submodularity. Thus the limit is an infimum of continuous functions of the marks, so $J$
is upper semicontinuous. Homogeneity gives the derivative formula. Squeezing between the
smallest and largest dilations shows that independent positive rescalings of the old
marks leave $J$ unchanged.

For horizontal $w$ let $f(t)=\delta(S,S+tw)$. Submodularity for consecutive translates
gives $2f(t)\ge f(0)+f(2t)$, with equality by convexity. Since $f(t)=t|w|+O_S(1)$ as
$t\to+\infty$ by transport, doubling gives $f(1)=f(0)+|w|$. Apply this identity with
shift $-w$ to $X$ and $(X,w)$. Subtraction gives $I(X,X-w;w)=I(X;w)$. As $-w\in X-w$, the
same holds with just $-w$ adjoined. Equivalently,
\begin{equation}\label{eq:opposite}
 \delta(X,w)+\delta(X,-w)=\delta(X)+\delta(X,w,-w).
\end{equation}
For the rest of this section take $d\ge1$ and fix a horizontal unit vector $V$.
Differentiate \eqref{eq:opposite} after adjoining $hV$ to $X$ at $h=0+$. For $w\ne0$ the
cost of inserting $hV$ between $\pm w$ is $O_w(h^2)$ by the triangle bound. Hence
\begin{equation}\label{eq:split}
 J_{X,w}(V)+J_{X,-w}(V)=J_X(V).
\end{equation}
In particular $-V$ is redundant since $J_{X,V}(V)=0$.

\subsection{The slope under a return}
For the insertion slope the comparison goes in the opposite direction to the rate inequality. We claim
\begin{equation}\label{eq:return}
 J_X(V)\le J^{\rm tan}_{\mathcal L X}(V).
\end{equation}
Put $b=U+tV$ with $t>0$. Horizontal translation identifies the tangent at $b$, including
its prices, with that at $U$. The right derivative of $h\mapsto\delta(S,b+hV)$ at zero is
at most $J^{\rm tan}_{0,\log_b S}(V)$. Indeed the increment is at most $I(S,b;b+hV)$. For
fixed $K>0$ freely insert the points a fraction $hK$ along the segments from $b$ toward
$S$, then discard $S$ to bound this insertion cost from above. Dividing by $h$ and taking
the tangent limit gives $I^{\rm tan}(0,K\log_b S;V)$. Take the infimum over $K$.

Apply this bound with $S=LX$ and let $e$ denote the new axial unit. The sector formula
gives $\log_b(Lx)=L\mathcal L x-e-tV$. By transport at the two endpoints, convexity and
rescaling of the old marks,
\[
 J_X(V)-2/t\ \le\ \frac{I(LX;tV)-2}{t}
 \ \le\ \frac{\delta(LX,b)-\delta(LX,U)}{t}
 \ \le\ J^{\rm tan}_{0,\mathcal L X-(e+tV)/L}(V).
\]
Take $L=t^2$ and let $t\to\infty$. Upper semicontinuity proves \eqref{eq:return}. If $X$
consists of the root and at most two other marks, the returns of Lemma~\ref{lem:pair}
preserve its price. Apply the rate inequality with $hV$ added and subtract the equality
at $h=0$. This reverses the iterated slope inequality, proving equality for these
returns.

\subsection{Finite sign cells}
Let $G$ be a standard Gaussian in $E$. A \emph{cell} $A$ is defined by finitely many
tests $n_j\cdot G\le0$ with nonzero horizontal normals $n_j$. Put
\[
 \mu(A)=\sqrt{2\pi}\,\E[(V\cdot G)_+\mathbf{1}_A],\qquad
 C_A(S)=1-\frac{J_{0,S,(n_j)}(V)}{\mu(A)}\quad(\mu(A)>0).
\]
Write $\Prob_A,\E_A$ for probability and expectation under the law weighted by $(V\cdot
G)_+\mathbf{1}_A$ and normalized to mass one. Call $C_A(S)$ the \emph{charge} of $S$ on
$A$.

In a flat, the maximum in \eqref{eq:flat} has right derivative $(V\cdot G)_+$ when all
old scores are nonpositive and zero otherwise. The derivative is dominated by $|V\cdot
G|$. Thus $J_{0,(n_j)}(V)=\mu(A)$, and for points $P_i+w_i$ with $w_i$ in a transverse
flat the charge is the probability that some $P_i\cdot G+w_i\cdot Z>0$, with $Z$ an
independent standard Gaussian there.

In general $0\le J_{0,S,(n_j)}(V)\le\mu(A)$ by diminishing returns.
Thus $0\le C_A\le1$, and null cells have zero slope. By
\eqref{eq:split} charges average with weights proportional to the masses under each
finite refinement. This also makes the definition independent of the chosen tests, by
taking a common refinement. A horizontal mark acts by its sign. On its positive side the
charge is one by the singleton formula, and on the negative side the mark repeats an
existing test.

A return preserves all old tests and adds an independent Gaussian coordinate under the
weighted law. The charge can only decrease by \eqref{eq:return}. For one or two marks the
returns into a flat preserve the charge on every cell. Indeed, splitting into all sign
patterns gives inequalities in the same direction whose weighted sum is equality by the
uncut slope comparison. Thus the flat probability formula applies to each pair with its
actual transverse angle.

For three marks $P_i+Y_i$ with unit transverse directions stationary at $\lambda$, we
will compare the charge with
\begin{equation}\label{eq:trial}
 C_{\lambda,A}=\Prob_A\{\exists i:\ P_i\cdot G+w_i\cdot Z>0\},
 \qquad |w_i|=1,\quad \sum_i\lambda_i w_i=0,
\end{equation}
where $Z$ is standard Gaussian in the plane of the $w_i$, independent of $G$. If
$(\sum_i\lambda_i P_i)\cdot G>0$ almost surely under $\Prob_A$, the charge is one. Indeed,
the horizontal point $\sum_i\lambda_i P_i$ minimizes the weighted sum of squared
distances by stationarity. It lies in the closed convex hull by metric projection and can
be added freely.

\subsection{A cell gain as a limit of ordinary gains}
Let $W$ be a horizontal unit vector with $W\cdot G>0$ almost surely under $\Prob_A$. By
splitting, $-W$ may be added to the normals without effect.

\begin{lemma}\label{lemma:cellgain}
For a fixed pivot $P$ the gain $C_A(S,P)-C_A(S)$ has convex upper level sets in the
shifts of spectators $X_i-u_iW$ in $S$. It decreases weakly on adjoining spectators.
\end{lemma}
\begin{proof}
Let $X$ consist of the root, the shifted marks, the normals and $-V,-W$. The gain times $\mu(A)$ is
\begin{equation}\label{eq:cellgain}
 J_X(V)-J_{X,P}(V).
\end{equation}
On a bounded shift box choose $\alpha>0$ with $1+\alpha u_i>0$. Rescale each moving
spectator by $\alpha/(1+\alpha u_i)$ to obtain a list $Y_*$ with the same slopes. Put
$Q=V+hP$, $t=h+h^3$ and $f(s)=\delta(Y_*,sV,sQ)$. Free insertion of $hV,hQ$ on the two
longer segments gives
\[
 I(Y_*,tV,hQ;tQ)=f(t)-f(h)-I(Y_*,hV,hQ;tV).
\]
Here $hV$ is free in the presence of $0,tV$, and $hQ$ in the presence
of $0,tQ$. After translation by $W$ the left side is an ordinary gain with root supplied by $-W$,
fixed pivot $W+tQ$ and moving marks $(W+\alpha X_i)/(1+\alpha u_i)$. Their inverse radii
are affine in the shifts, with zero marks discarded.

Divide by $h^3$. The secant of $f$ tends to $J_X(V)$ as $h\downarrow0$, by convexity. Indeed, bracket it by the secants
on $[0,h]$ and $[t,2t]$. As $f(s)=\delta(Y_*,sV)+O(sh)$ by
transport, both outer secants tend to $J_X(V)$. Translating the last insertion by $-hV$ and dilating by $h^{-3}$ gives
\[
 I\big(0,h^{-3}(Y_*-hV),P/h;V\big)\longrightarrow J_{X,P}(V).
\]
For $0<h<1$ all old marks in this insertion lie in the convex hull of
$2h^{-3}(Y_*,P)$. Indeed, $0,-V\in Y_*$ and $y-hV$ is the midpoint of
$2y$ and $-2hV$. Diminishing returns therefore bounds the insertion
cost below by $I(2h^{-3}(Y_*,P);V)$, which tends to $J_{X,P}(V)$.
For the upper bound shorten to $K(Y_*-hV),KP$,
let $h\downarrow0$ with $K$ fixed, then infimize over $K$. Thus \eqref{eq:cellgain} is a
pointwise limit of positive multiples of ordinary gains. Both convexity of the reciprocal
(with $1/0=+\infty$) and
diminishing returns pass to the limit, giving the assertion.
\end{proof}

Raising a mark along $W$ increases the charge by at most its singleton increase. In the
presence of the higher mark the lower one is redundant by rescaling and the midpoint rule
with $-W$. Apply the lemma to adding the higher mark with the lower one present.

Finally, finitely many sign tests suffice to make the spherical diameter of every cell
arbitrarily small. For a prescribed separation, pairs of unit directions at least that
far apart form a compact set. Each pair is strictly separated by a normal, so finitely
many normals suffice. Choosing $W$ in each resulting cell of positive mass gives $W\cdot
G/|G|\to1$ uniformly as the diameter tends to zero.

\section{One circle test for both gains}\label{sec:circle}
A function $G$ with convex upper level sets satisfies
$G(z)\ge\min\{G(z-e),G(z+e)\}$ on every segment in its domain.
A smooth lower bound $J$ touching $G$ at $z$ therefore cannot satisfy
\begin{equation}\label{eq:test}
 \nabla J(z)\ne0,\qquad J_{ee}(z)>0
       \quad\text{for some }e\ne0,\quad e\cdot\nabla J(z)=0.
\end{equation}
Indeed Taylor expansion gives $J(z\pm he)>J(z)$ for both signs and all sufficiently small
$h>0$. The same argument works with $o(1)$ error at contact if the
increases at two fixed steps stay bounded away from zero.

\subsection{Arcs and the two measures}
For a planar unit vector $w_i$ and threshold $t_i$, consider the arc $b\,w_i\cdot u>t_i$
on the circle of unit directions $u$. Its half-angle is
$\alpha_i(b)=\arccos(\max(-1,\min(1,t_i/b)))$. We also index
half-angles by the thresholds themselves.
Integrate angular length with measure $b h(b)\,db$ for $b>0$. Write $S(t)$ for the
integrated length of one arc and $I_\phi(x,y)$ for the integrated overlap of two arcs at
gap $\phi$. We use two choices of $h$.

\topic{Gaussian scores}
For $d\ge1$ let $B$ have the law $\chi_{d+1}/\sqrt d$,
where $\chi_{d+1}$ denotes the norm of a standard Gaussian in dimension
$d+1$. Let $Z$ be an independent standard planar Gaussian. The law of $Z/B$ has planar density $h(|z|)$, where
\[
 2\pi h(b)=\mathbb E[B^2 e^{-b^2 B^2/2}]
          =(1+1/d)(1+b^2/d)^{-(d+3)/2}.
\]
We allow $d=\infty$, meaning $B=1$. The thresholds here can have either sign.

\topic{Ordinary radii}
Take $t_i=1/r_i>0$ and $h(b)=1/(2b^3)$. Integrating the union first in $b$ gives
$\tfrac12\max_i(r_i w_i\cdot u)_+$. The angular integral is half the perimeter of the
convex hull of the tips and the root, by Cauchy's perimeter formula, equivalently
\eqref{eq:flat}. In particular $S(1/r)=r$. In both families $h$ is positive and
decreasing and $\log h(e^s)$ is concave in $s$.

For $0<\phi<\pi$ let $R_\phi$ be the distance from the origin to the intersection of the
two threshold lines. Then
\begin{equation}\label{eq:gap}
 -\partial_\phi I_\phi(x,y)=\int_{R_\phi}^\infty b h(b)\,db .
\end{equation}
At radius $b$ the overlap loses one unit of angular length per unit gap precisely when
one endpoint of the first arc is inside the second and one is outside. Substituting the
two endpoints gives $(y-x\cos\phi)^2<(b^2-x^2)\sin^2\phi$, equivalently $b>R_\phi$.
Containment, disjointness and full coverage give zero derivative.
Integration gives \eqref{eq:gap}, including $R_\phi=0$ for Gaussian scores.

For Gaussian scores one can also condition on $B$ and apply Plackett's
formula \cite{Plackett} at correlation $\cos\phi$. This gives
\[
 -\partial_\phi I_\phi(x,y)
 =\frac{1}{2\pi}\E\exp(-B^2R_\phi^2/2)\le\frac{1}{2\pi}.
\]
Thus the overlap is $1/(2\pi)$-Lipschitz in the gap, including at $0$
and $\pi$ by continuity. See \cite[Section~2]{Chatt} for a related
interpolation argument for smooth Gaussian functionals.

\subsection{Contact with a balanced trial}
Three noncollinear balancing vectors have cyclic gaps $\beta_{ij}$
in $(0,\pi)$ summing to $2\pi$. Conversely these gaps determine
the normalized weights by $\lambda_i\propto\sin\beta_{jk}$ for
$\{i,j,k\}=\{0,1,2\}$, by the sine law.
Let three unit directions $w_i$ be balanced with such gaps. Suppose $\sum_i\lambda_i t_i>0$. No point satisfies all
three strict inequalities, by taking their weighted sum. This persists
under small gap variations, since the balancing weights vary continuously.
Thus the integrated union equals the sum of the three singleton values
minus the three pair overlaps. At a local maximum of the union under free gap variations,
\eqref{eq:gap} forces all three intersection radii to agree. Consider the intersection
$Q=\{z\in\R^2:w_i\cdot z\le t_i\text{ for all }i\}$ of the three
complementary half-planes. At the intersection $z_{ij}$ of the $i$th
and $j$th threshold lines, balance gives
\[
 w_k\cdot z_{ij}=t_k-\frac{\lambda\cdot t}{\lambda_k}<t_k,
 \qquad \{i,j,k\}=\{0,1,2\}.
\]
Thus all three intersections are vertices of $Q$. Since the normals
positively span the plane, $Q$ is a bounded triangle. Its vertices lie
on a circle of radius $R$ about zero. Each side cuts off
the arc that omits the remaining vertex, so the arcs tile the circle even when a
threshold is negative. Thus
\begin{equation}\label{eq:tile}
 \gamma_i=\arccos(t_i/R),\qquad
 \sum_i\gamma_i=\pi,\qquad
 \beta_{ij}=\gamma_i+\gamma_j,\qquad t_i+t_j>0.
\end{equation}
These relations give a smooth trial for nearby thresholds (Figure~\ref{fig:contact}).
Indeed, the derivative of $\sum_i\gamma_i$ in $R$ is
$(\sum_i\cot\gamma_i)/R>0$, since each pair of cotangents has positive sum.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={text=black},line join=round,line cap=round,font=\small]
\begin{scope}[xshift=-3.55cm,scale=1.68]
 \fill[mediumgray!6] (21:1)--(159:1)--(263:1)--cycle;
 \draw[mediumgray,line width=1.5pt] (21:1) arc(21:159:1);
 \draw[lightarc,line width=1.5pt] (159:1) arc(159:263:1);
 \draw[ink,line width=1.5pt] (263:1) arc(263:381:1);
 \draw[ink,thick] (21:1)--(159:1)--(263:1)--cycle;
 \foreach \a in {21,159,263}{\draw[muted,dashed,thin] (0,0)--(\a:1);\fill[ink] (\a:1) circle(0.025);}
 \foreach \a/\b/\c in {90/69/mediumgray,211/52/lightarc,322/59/ink}{
   \draw[\c,->,thick] (0,0)--(\a:{cos(\b)});
 }
 \fill[ink] (0,0) circle(.024);
 \node[above] at (90:1.02) {$2\gamma_a$};
 \node[below left] at (211:1) {$2\gamma_x$};
 \node[below right] at (322:1) {$2\gamma_y$};
\end{scope}
\begin{scope}[xshift=3.55cm,yshift=-.68cm,scale=.825]
 \coordinate (P) at (90:{1/cos(69)});
 \coordinate (Q) at (211:{1/cos(52)});
 \coordinate (R) at (322:{1/cos(59)});
 \fill[mediumgray!5] (P)--(Q)--(R)--cycle;
 \draw[ink,thick] (P)--(Q)--(R)--cycle;
 \draw[mediumgray,line width=1.2pt] (0,0) circle(1);
 \foreach \a in {21,159,263}{\draw[muted,dashed] (0,0)--(\a:1);\fill[mediumgray] (\a:1) circle(.047);}
 \foreach \p/\c in {P/mediumgray,Q/lightarc,R/ink}{\draw[\c,thick] (0,0)--(\p);\fill[\c] (\p) circle(.05);}
 \fill[ink] (0,0) circle(.047);
 \node[above] at (P) {$w_a/a$};
 \node[below left] at (Q) {$w_x/x$};
 \node[below right] at (R) {$w_y/y$};
 \node[left] at (0,0) {$0$};
\end{scope}
\end{tikzpicture}
\caption{The same contact in the two descriptions, drawn with positive thresholds and $R=1$. Left, the three threshold lines cut the circle into arcs. Right, the three tips at reciprocal thresholds have the unit circle as incircle. The left vertices are the right tangency points.}
\label{fig:contact}
\end{figure}

We now construct the lower bound used in both applications
(Table~\ref{tab:two}). Choose a positive pivot threshold $a$ and
denote the spectator thresholds by $x,y$, ordered so $x\ge |y|$ at
the original contact. Keep $a$ fixed. Let
$\beta=\gamma_x+\gamma_y$ at the original contact, and let the actual spectator angle be
$\theta\ge\beta$. Even as the trial gaps change with the thresholds, \emph{keep these two
angles fixed in the bound}. Write $C_*$ for the nearby trial union given by \eqref{eq:tile},
$B_\theta=S(x)+S(y)-I_\theta(x,y)$ for the actual spectator pair, and take
$0\le\sigma\le1$. Then
\begin{equation}\label{eq:support}
\begin{aligned}
 C_*-\sigma B_\theta-(1-\sigma)(S(x)+S(y))
 &\ge S(a)-I_{2\pi-2\beta}(a,a)+J(x,y),\\
 J(x,y)&=-2I_\beta(x,y)+\sigma I_\theta(x,y),
\end{aligned}
\end{equation}
with equality at the center.

Indeed, the sum of two half-angles increases toward $\pi$ once
both arcs are active, since their thresholds have positive sum.
Below the new tiling radius the three trial overlaps therefore vanish.
Above it the arcs cover the circle, since the complementary triangle
lies inside the disk. With $\alpha_i=\alpha_i(b)$ the sum of trial
overlap lengths is $2\sum_i\alpha_i-2\pi$, or equivalently
\[
 2(\alpha_x+\alpha_y-\beta)+(2\alpha_a-(2\pi-2\beta)).
\]
Each parenthesis is bounded above by the overlap length at its
indicated fixed gap. For the spectators $|\alpha_x-\alpha_y|<\beta$ at the new tiling
radius by continuity, and the difference in absolute value decreases thereafter. The two
copies of the pivot have identical half-angles.
Thus the total overlap of the moving trial is at most
$2I_\beta(x,y)+I_{2\pi-2\beta}(a,a)$. At the original contact these bounds are equalities
and the fixed overlaps also vanish below the circle. Indeed, their
endpoints meet precisely on that circle. This proves \eqref{eq:support}.

\subsection{Integrating over a fixed angle}
\begin{lemma}[Tangent test]\label{lem:angle}
If $x\ge|y|$, $x+y>0$, $0<\beta<\pi$, $y>x\cos\beta$ and $\beta\le\theta\le\pi$, the
function $J$ in \eqref{eq:support} satisfies \eqref{eq:test}. These conditions hold at
\eqref{eq:tile}.
\end{lemma}
\begin{proof}
Use $p=(x+y)/2$, $q=(x-y)/2$, $r=q/p$ and $T=\cot(\beta/2)$. Thus $rT^2<1$. At the
tiling, $y-x\cos\beta=R\sin\gamma_x\sin\beta>0$. In the frame of the angle bisector the
intersection at gap $\phi$ has coordinates $p/\cos(\phi/2),q/\sin(\phi/2)$. With
$t=\cot(\phi/2)$ its radius is $b$, where
\[
 b^2=(1+t^2)(p^2/t^2+q^2).
\]
Overlap vanishes at $\pi$ because $x+y>0$. Integrating \eqref{eq:gap} in the gap gives fixed limits
\[
 J=-2\int_0^T\chi(t)\int_b^\infty s h(s)\,ds\,\frac{dt}{1+t^2},
 \qquad\chi(t)=2-\sigma\mathbf{1}_{\{t<\cot(\theta/2)\}} .
\]
For $p>0$ this integral is smooth and even in $q$. Thus at $x=y$
we can step to either side of $q=0$ without reordering the spectators.
Write $H=h(b(t))$, $M=-b h'(b)/h(b)$ and take expectations for the probability
proportional to $\chi H\,dt/t^2$. The radius $b$ decreases since $rt^2<1$. Thus $H$
increases and $M$ is nonnegative and nonincreasing by log-scale concavity.

Differentiation gives $J_p=2p\int_0^T\chi H\,dt/t^2>0$ and $k=J_q/J_p=r\mathbb E t^2<1$.
In the $(p,q)$ coordinates take the level tangent $e=(-k,1)$. A second differentiation gives
\begin{equation}\label{eq:loss}
 \frac{pJ_{ee}}{J_p}=A-\mathbb E\!\left[M\frac{(k-rt^2)^2}{1+r^2t^2}\right],
 \qquad A=\mathbb E t^2+k^2 .
\end{equation}
These derivatives are continuous through $\theta=\pi$ and $d=\infty$. Indeed $b\ge p/t$
and $b^2h(b)(1+M)$ is bounded at infinity, uniformly for our laws. In the Gaussian case
$2\pi$ times this expression is $\mathbb E[(bB)^2(1+(bB)^2)e^{-(bB)^2/2}]$ by
conditioning. This bounds $H(1+M)/t^2$ locally uniformly for $p>0$.

Write $m=\E t^2$, so $k=rm$ and $A=m+k^2=m(1+rk)$.
Denote the expectation subtracted in \eqref{eq:loss} by $L$.
Both $M$ and $k-rt^2$ are nonincreasing, and the latter has mean
zero. Thus $\E[M(k-rt^2)]\ge0$ by covariance. Adding
$(1-k)\E[M(k-rt^2)]/(1+r)$ to $L$ replaces one factor $k-rt^2$
in its numerator by $(1+rk)(1-rt^2)/(1+r)$. Since
\[
 g(t)=\frac{tH'(t)}{H(t)}
      =M\frac{1-r^2t^4}{(1+t^2)(1+r^2t^2)}\ge0 ,
\]
we obtain
\[
 \frac LA\le \E\left[g(t)\frac{r(1+t^2)}{(1+r)(1+rt^2)}
                       \left(1-\frac{t^2}m\right)\right]
       <\frac{\E[g(t)(T-t)^2]}{T^2-m}\le1 .
\]
For the strict inequality, the fraction multiplying $g$ lies in
$[0,1)$, and
\[
 (T^2-m)(1-t^2/m)=(T-t)^2-(m-Tt)^2/m .
\]
Use this identity where $t^2<m$ and discard the nonpositive part
elsewhere. The first region has positive mass and $g>0$ there.
For the last inequality, let $Z_0=\int_0^T\chi H\,dt/t^2$. Then
\[
 Z_0\E[g(t)(T-t)^2]
   =\int_0^T\frac{(T-t)^2}{t}\,\chi\,dH
   \le\int_0^T\frac{(T-t)^2}{t}\,d(\chi H)
   = Z_0(T^2-m).
\]
The jump of $\chi$ is nonnegative. Integration by parts gives the
last equality because $-((T-t)^2/t)'=(T^2-t^2)/t^2$ and the
boundary terms vanish. Thus $J_{ee}>0$ also when $q=0$, $\theta=\beta$
or $\theta=\pi$.
\end{proof}

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}
   >{\raggedright\arraybackslash}p{.362\linewidth}
   >{\raggedright\arraybackslash}p{.37\linewidth}@{}}
\toprule
 & \textbf{Finite cells, Section~\ref{sec:signed}} & \textbf{Radial prices, Section~\ref{sec:radial}}\\
\midrule
Variables & Signed score thresholds & Inverse radii of the tips\\
Gain inequality & Lemma~\ref{lemma:cellgain} & Proposition~\ref{prop:gain}\\
Why gaps vary & A return decreases the density penalty & The comparison holds at boundary weights\\
Contact circle & Circumcircle of the triangle of threshold lines & Incircle of the triangle of tips\\
Smooth term & $-2I_\beta+I_\theta$ with a small density penalty & $-2I_\beta+\sigma I_\theta$ with $0<\sigma<1$\\
Limit to control & Increasing dimension and vanishing weights & Possibly unbounded pivot radius\\
\bottomrule
\end{tabular}
\caption{The two applications of the circle test. In both, the trial gaps move while the two angles in the smooth lower bound stay fixed.}
\label{tab:two}
\end{table}

\section{Comparison on finite cells}\label{sec:signed}

\begin{prop}\label{prop:signed}
For every stationary triple of transverse unit rays $Y_i$ with positive
weights $\lambda_i$, every choice of horizontal components $P_i$ and
every cell $A$ of positive mass, the trial in \eqref{eq:trial} satisfies
\[
             C_A\big((P_i+Y_i)_i\big)\ \ge\ C_{\lambda,A}.
\]
\end{prop}

The circle test requires freedom to vary the three gaps. Here they
are determined by the weights, and a small change of weights can
destroy stationarity. To overcome this obstacle we penalize the
density of each Gaussian score at zero. A return restores stationarity
and decreases the penalty enough to cover the change in trial angles.

\subsection{The penalized maximum}
Abbreviate the charge of the three marks to $C_A$. Suppose
$D=C_{\lambda,A}-C_A>\delta_0>0$ for some choice of the data.
Consider this product and all products obtained from it by finitely
many transverse returns, keeping $V$ fixed. For $\eps>0$ set
\[
 b_i=\E_A e^{-(P_i\cdot G)^2/2},\qquad
 f_\eps(u)=\max\{1,\tfrac12+\eps/u\},\qquad
 M_\eps=\sup\left(D-\eps\sum_i f_\eps(\lambda_i)b_i\right).
\]
The supremum runs over all data of the proposition in these products.
Here $b_i/\sqrt{2\pi}$ is the density at zero of $P_i\cdot G+N$ for
an independent standard normal $N$. Fix $\eps$ so small that the
original example gives $M_\eps>\delta_0$.

The expression being maximized averages exactly under finite
refinements. Hence we may take a maximizing sequence with spherical
cell diameters tending to zero and with vanishing oscillations of
all three thresholds
\[
 s_i(\omega)=-\sqrt d\,P_i\cdot\omega,\qquad \omega=G/|G|.
\]
Indeed, refine each cell until the three functions vary as little
as desired and keep a part with at least the original value.
Choose a unit direction $W$ in each cell and put $s_i=s_i(W)$.
A shift $P_i\mapsto P_i-u_iW/\sqrt d$ adds $u_iW\cdot\omega$ to
the threshold, with $W\cdot\omega=1+o(1)$ uniformly.
The linear bias in $\Prob_A$ gives $B=|G|/\sqrt d$ the law
$\chi_{d+1}/\sqrt d$ independently of $\omega$. Thus conditionally
on $\omega$ the trial uses $Z/B$ at thresholds $s_i(\omega)$ and
the integrand for $b_i$ after radial averaging is
\[
 b_d(s_i(\omega)),\qquad
 b_d(t)=\E e^{-B^2t^2/2}=(1+t^2/d)^{-(d+1)/2}.
\]

\topic{Compactness}
Let $p_i$ denote the singleton probability. The trial union of any
two events is bounded by the corresponding charge by angle comparison
and \eqref{eq:gap}. Dropping mark $i$ from the charge and bounding its
contribution to the trial by $p_i$ gives $D\le p_i$. Also $D\le1-p_i$.
Since eventually $D>\delta_0$, the $s_i$ stay bounded. Indeed the laws
of $Z/B$ are uniformly tight, as $B>0$ and $B\to1$ in probability when
$d\to\infty$.

Pass to limits of the thresholds, weights, actual angles, trial gaps
and $d$, allowing $d=\infty$ with $B=1$. The explicit probabilities
converge by continuity. No limit of the cones is needed.
A collinear trial limit would leave at most two effective events,
since among parallel scores only the lowest threshold matters.
Their union is bounded by the corresponding charge, a contradiction.

Moreover $\lambda\cdot s$ has strictly positive limit. Otherwise
raising all marks by $o(1)W/\sqrt d$ would make the weighted threshold
sum strictly negative throughout the cell. The horizontal barycenter
would then force charge one. Yet the charge increases by $o(1)$ by the
singleton bound following Lemma~\ref{lemma:cellgain}, since $\E B\le\sqrt2$
and the normal density is bounded. This contradicts $D>\delta_0$.

These exclusions depend only on the fixed deficit, so they also hold
along sequences with $\eps\downarrow0$. Indeed, given a sequence
of limiting data, choose a late cell from the $j$th maximizing sequence
approximating those data within $1/j$ and still satisfying $D>\delta_0$.
In particular $b_i\ge c>0$
uniformly even under small shifts. Since $f_\eps(u)\ge\eps/u$
and the penalty is eventually less than one, $\lambda_i>c\eps^2$. For fixed
$\eps$ the limiting gaps are therefore strictly between zero
and $\pi$. A zero gap would force collinearity, and a lone gap $\pi$
would force a zero weight by the sine rule
$\lambda_i\propto\sin\beta_{jk}$.

\subsection{Varying the trial weights}
For this fixed $\eps$ we claim that on all late cells
\begin{equation}\label{eq:free}
 C_{\nu,A}-C_A-\eps\sum_i f_\eps(\nu_i)b_i\le M_\eps
\end{equation}
on a common neighborhood of $u=0$ and the limiting trial weights.
All terms use the shifted placements. The weights $\nu$ need only
admit a noncollinear planar balance. Take the neighborhood small enough
that the $\nu$-weighted threshold sum stays positive throughout each cell.
If $\nu$ is stationary for the original rays, \eqref{eq:free} holds by definition.

Otherwise return along the direction of the transverse barycenter
for $\nu$. With the notation of Section~\ref{sec:transfer},
stationarity at $\lambda$ gives
\[
 0<\Delta=\nu\cdot v\le\|\nu-\lambda\|\,\|v\|,\qquad a_i=\sqrt{1-v_i^2}.
\]
Keep the old cell and bias $V$. The charge cannot increase, and the
Gaussian coordinate $N$ on the new axis is independent of the old
weighted law. Suppose first that all $a_i>0$. Rescale the returned
marks by $1/a_i$. The residual unit rays are stationary with weights
$\lambda'_i=\nu_i a_i/\sum_j\nu_j a_j\ge\nu_i a_i$. Completing the square
gives $\E_N e^{-(s+v_iN)^2/(2a_i^2)}=a_i e^{-s^2/2}$ at $s=P_i\cdot G$.
Thus $b'_i=a_i b_i$, and
\[
 a_i f_\eps(\lambda'_i)
 \le\max\{a_i,a_i/2+\eps/\nu_i\}
 \le f_\eps(\nu_i)-(1-a_i)/2.
\]
Since $1-a_i\ge v_i^2/2$, the penalty drops by at least
$c\eps\|v\|^2/4$.

To estimate the loss in the trial, undo the rescaling of its scores.
With $e$ the new axis and $w'_i$ balancing the residuals in a plane
orthogonal to $e$, the unit vectors $z_i=v_i e+a_i w'_i$ satisfy
$\sum_i\nu_i z_i=\Delta e$. The old and new trials now use, respectively,
planar scores at weights $\nu$ and the scores of the $z_i$ against
a standard Gaussian in three dimensions. Squaring
$\nu_i z_i+\nu_j z_j=\Delta e-\nu_k z_k$ yields
\[
 z_i\cdot z_j-\cos\beta_{ij}(\nu)
       =\frac{\Delta(\Delta-2\nu_k v_k)}{2\nu_i\nu_j}.
\]
The trial weights and gap sines are bounded away from zero for fixed
$\eps$. Hence the angle changes are
$O_\eps(\|\nu-\lambda\|\|v\|^2)$ in a small enough neighborhood.
Conditionally on the old $G$, the singleton probabilities are unchanged,
and each pair overlap changes by at most the angle change divided by
$2\pi$ by \eqref{eq:gap}. The old triple intersection is empty by
positivity of the weighted threshold sum. The new one enters
inclusion-exclusion with a plus sign. Thus the loss in union
probability is at most of the same order.

If some $a_i=0$, retain the axial vector $v_i e$ in the calculation.
The residuals are absent or form an opposite pair. Splitting on
the horizontal events gives equality of the returned trial and charge.
Assign this auxiliary configuration penalty zero. Its penalized
value is then $0<M_\eps$, and the penalty drop is at least $3c\eps$,
which suffices even if every transverse length vanishes.

In either case the returned value is at most $M_\eps$ and at least the
left side of \eqref{eq:free} plus
$(c\eps/4-C_\eps\|\nu-\lambda\|)\|v\|^2$ for a fixed
$C_\eps$. Shrinking the neighborhood proves the claim.

\subsection{Free gaps and the circle test}
At unchanged thresholds subtract the central value from
\eqref{eq:free}. The charge cancels. Passing to the limiting data
at fixed $\eps$ gives a local maximum of the penalized trial
under free gap variations of sum $2\pi$, using the sine rule for
the weights.

These limiting maxima stay away from zero weights as $\eps\downarrow0$.
Otherwise a subsequence tends to a lone gap $\pi$ with the other gaps
interior. The weights on the opposite directions tend to $1/2$ each,
so the sum of their thresholds stays positive. Their intersection
radius tends to infinity, while the other two stay bounded. Decrease
the largest gap at speed one and increase the others at half speed.
By \eqref{eq:gap} this strictly increases the trial union to first order
for late terms, since the first radial tail tends to zero and the others
stay positive. The small weight increases by the sine rule, and the
other two factors $f_\eps$ are locally one. The penalty cannot
increase, contradicting local maximality.

Thus for sufficiently small $\eps$ all weights exceed $2\eps$
and the factors are locally one. The trial has a free maximum in the gaps,
so \eqref{eq:tile} holds. The resulting contacts stay in a compact
range. Indeed $\max_i|s_i|\le R\le2\max_i|s_i|$ since some
$\gamma_i\le\pi/3$, and $\lambda\cdot s$ stays positive. The
half-angles $\gamma_i$ stay interior since $\gamma_i=\pi-\beta_{jk}$.

Take the largest threshold as pivot $a>0$, and order the others as
$x\ge|y|$ by \eqref{eq:tile}. Write $\theta$ for the limiting actual
spectator angle. In \eqref{eq:support} use $\sigma=1$. Up to a constant
the lower bound for the limiting trial minus the actual spectator pair
and the penalty is
\[
                J(x,y)-\eps\big(b_d(x)+b_d(y)\big).
\]
It satisfies \eqref{eq:test} for all sufficiently small $\eps$ by
Lemma~\ref{lem:angle}, compactness of the contacts and continuity
through $\theta=\pi$ and $d=\infty$. Here
$b_d(t)\to e^{-t^2/2}$ in $C^2$ on compact intervals.

Fix such an $\eps$ and a subsequence along which the explicit data
converge. At the limiting contact take two opposite steps along the
level tangent, short enough that both steps and their smooth tiling
weights lie in the neighborhood of \eqref{eq:free}. This neighborhood
may depend on $\eps$. Apply both shifts along $W$ to the same late cell. By \eqref{eq:free} the true
pivot gain is at least the trial union minus the actual spectator pair,
the penalty and $M_\eps$. This bound is exact up to $o(1)$ at the center.
All its explicit terms converge at the center and both steps because
the threshold errors tend uniformly to zero. By \eqref{eq:support}
both limiting lower bounds strictly increase. Hence both shifts
increase the true gain on the same cell, contradicting
Lemma~\ref{lemma:cellgain}. This proves Proposition~\ref{prop:signed}.
\hfill$\square$

\section{From the boundary to the interior}\label{sec:radial}

We finish the proof of Theorem~\ref{thm:stat}. Fix the three unit rays and write
$F=F_X(r)$, $P=P_\lambda(r)$. If one radius is zero, Lemma~\ref{lem:pair}
gives $F\ge P$, since the actual
angle is at least the trial angle. If the trial directions are collinear,
$P$ is the distance between the two extreme tips, again at most $F$.
We may therefore take all radii positive.

\subsection{Boundary weights}
The stationary weights form a relatively closed subset of the open
weight simplex. At a boundary point $\lambda$, take nonstationary
weights $\nu\to\lambda$. For each $\nu$ return at the direction of
the barycenter of the three unit rays. With the notation of
Section~\ref{sec:transfer}, stationarity at $\lambda$ gives
\[
 0<\nu\cdot v\le \|\nu-\lambda\|\,\|v\|\longrightarrow0.
\]
Let $V$ be the new axial unit vector and $X$ the returned list of
tips with the root. Construct a comparison list $W$ in a separate
Euclidean space $\R\oplus\R^2$ with price \eqref{eq:flat}. Identify
the first coordinate with the axis of $V$. Retain the root, the radii
and the axial components. Replace the transverse unit directions by
planar ones balancing at weights proportional to $\nu_i a_i$. If any
$a_i$ vanishes, the remaining directions form an opposite pair or
there are none.

To compare prices, insert the endpoints of an expanding interval on
the axis. For $t\ge0$, the opposite-point identity \eqref{eq:opposite}
gives
\[
 f_X(t):=\delta(X,tV,-tV)
       =\delta(X,tV)+\delta(X,-tV)-\delta(X).
\]
Define $f_W$ analogously. Taking right derivatives term by term gives
\[
 f'_{X,+}(t)=J_{0,X-tV}(V)+J_{0,X+tV}(-V)\le f'_{W,+}(t).
\]
Indeed, when moving $tV$ to $(t+h)V$ we may keep $tV$ for free.
Translating it to zero gives the first insertion derivative, and the
other endpoint gives the second. Apply Proposition~\ref{prop:signed}
on the one-dimensional axis with each choice of sign, rescaling the
nonzero transverse lengths to one. A larger charge means a smaller
insertion derivative. Horizontal marks, including the translated root,
give the same sign tests on both sides. If a transverse length vanishes,
the pair formula suffices.

The functions are Lipschitz by transport. Both equal $2t+O(1/t)$ as
$t\to\infty$, since the distances from each fixed mark to the endpoints
sum to $2t+O(1/t)$ and its insertion costs at most half the excess over
$2t$. Integration therefore gives
$F\ge f_X(0)\ge f_W(0)$. Dropping the flat root leaves half the
perimeter. The $\nu$-weighted sum of the flat unit directions has norm
$|\nu\cdot v|$, so every limit of their Gram matrices is the unique
balancing Gram matrix at $\lambda$. This proves $F\ge P$ on the boundary.

\subsection{An incircle at a maximum}
Write $S_0=\sum_i r_i$. Suppose some $P>F$ and set
\[
 \sigma=\inf_{P>F}\frac{S_0-P}{S_0-F}\in[0,1),
\]
varying the radii and the positive stationary weights. Both prices are
at most $S_0$ by the triangle inequality and transport, respectively.
Thus for all admissible choices
\begin{equation}\label{eq:radial}
 \sigma F\ge P-(1-\sigma)S_0.
\end{equation}
Along a minimizing sequence maximize $P$ at each fixed choice of radii.
We show that this can be done with all small gap variations allowed.

Call a triple of gaps $0<\beta_{ij}<\pi$ of sum $2\pi$ admissible if
the weights $\lambda_i\propto\sin\beta_{jk}$ are stationary. Maximize
over the compact closure of these triples. Collinear limits cannot
violate the comparison. In a small ball about a maximum with $P>F$,
the deficit stays positive. Intersect the ball with the open triangle
of gaps. There admissibility is closed by continuity of the weights and
open by the boundary comparison. The intersection is connected and
contains admissible approximants, so all of it is admissible. If one
gap were $\pi$, we could increase $P$ by reducing that gap and adding
half the change to each of the others. Indeed the corresponding edge
derivative vanishes at $\pi$ and the other derivatives are positive.
Thus the maximum is interior.

The derivative of the length of edge $jk$ in its gap is
$r_jr_k\sin\beta_{jk}/|r_jw_j-r_kw_k|$, the distance from zero to
its line. The three distances agree at the maximum. By positive
balance zero is interior, hence it is the incenter.

\subsection{Normalize the incircle and apply the circle test}
By homogeneity take the inradius to be one. Let $\alpha_i$ be half
the interior angle at tip $i$. Splitting each edge at tangency gives
\[
 1/r_i=\sin\alpha_i,\qquad
 \sum_i\alpha_i=\pi/2,\qquad
 \beta_{jk}=\pi/2+\alpha_i,\qquad P=\sum_i\cot\alpha_i.
\]
This is \eqref{eq:tile} at $R=1$ with $\gamma_i=\pi/2-\alpha_i$.
Consequently
\[
 \frac{\pi}{4}\le S_0-P=\sum_i\tan(\alpha_i/2)\le1,\qquad
 P-F\le\cot(\max_i\alpha_i)\le\sqrt3 .
\]
The first bounds follow from $\tan t\ge t$ and the addition formula.
For the second, $F$ dominates the trial edge opposite the largest
$\alpha_i$ by angle order, and that edge has length
$\cot\alpha_j+\cot\alpha_k$.

It follows that $S_0-F$ is bounded, $\sigma>0$, and the slack in
\eqref{eq:radial} tends to zero. Since the ratios tend to $\sigma<1$,
$P-F$ stays bounded away from zero. Thus $\max_i\alpha_i$ stays away
from $\pi/2$. Pass to a subsequence with the angles converging in a
fixed order. All limiting gaps are strict and at most one radius can
diverge. The limiting gaps are interior to the admissible set. Indeed,
otherwise the limiting weight is on the stationary boundary. Align the
longest trial ray with its limit. Replacing the other two directions by
their limits moves only bounded tips by $o(1)$, contradicting the
boundary comparison at the same finite radii.

Choose the longest tip as pivot, with inverse radius $a$, and denote
the remaining inverse radii by $x\ge y$. Their limits are positive.
Let $\beta$ be the central trial gap between these spectators and
$\theta\ge\beta$ their actual angle. For each late center the nearby
tiling trials at fixed $a$ are admissible on a common neighborhood.
Indeed the derivative in $R$ of the angle sum in \eqref{eq:tile} at
one is $\sum_i\tan\alpha_i\ge\pi/2$, even in the limit $a=0$.
The support estimate \eqref{eq:support} is uniform there as well,
since $\beta-|\gamma_x-\gamma_y|=2\min(\gamma_x,\gamma_y)$
at the center stays bounded away from zero.

Use the ordinary radial measure of Section~\ref{sec:circle}. The rooted
spectator pair costs $B_\theta=1/x+1/y-I_\theta(x,y)$. Subtract
$\sigma B_\theta$ from \eqref{eq:radial} and apply \eqref{eq:support}
with the two central angles held fixed. The pivot gain $G_a=F-B_\theta$
satisfies
\[
 \sigma G_a(x,y)\ge
 \frac{\sigma}{a}-I_{2\pi-2\beta}(a,a)
 +\underbrace{\big[-2I_\beta(x,y)+\sigma I_\theta(x,y)\big]}_{J(x,y)}
\]
with slack $o(1)$ at the centers. Compare the right side to its central
value before taking limits, so the two pivot terms cancel.

Lemma~\ref{lem:angle} applies at the limiting spectator data, including
$\beta=\pi/2$ if $a\to0$. Take two fixed short opposite steps along
the tangent to the limiting level curve of $J$. By continuity both
increases in $J$ stay bounded below by a positive constant for all
late centers. Thus both steps increase the true gain, contradicting
convexity of its upper level sets by Proposition~\ref{prop:gain}.
This proves Theorem~\ref{thm:stat}.\hfill$\square$

\section{Consequences and equality}\label{sec:further}

\subsection{Direct sums}
By Strassen's spectral formula, asymptotic rank is additive on a direct
sum exactly when one spectral point maximizes on every summand
\cite[Theorem~4.8]{WZ}. We use the rectangular formula to separate the maximizing
spectral points of tensors with slightly different dimensions.

\begin{cor}\label{cor:sum}
Fix a field $K$ and an integer $p\ge2$. Along a sequence of side lengths
$N\to\infty$ there are symmetric zero-one tensors
$A_1,\ldots,A_p\in(K^N)^{\otimes3}$ with all local ranks equal to $N$ and
\[
 \arank_K(A_i)=N^{2/\sqrt3+o(1)},\qquad
 \frac{\arank_K(A_1\oplus\cdots\oplus A_p)}
      {\sum_i\arank_K(A_i)}\ \longrightarrow\ \frac1p .
\]
This ratio is always at least $1/p$, since each summand is a restriction.
\end{cor}

\begin{proof}
Write $\arank=\arank_K$. For a triple $a$
of positive triangle side lengths,
the sine law and the right triangle criterion give
\[
 U(a)=\min\left\{d\ge\max_j a_j:
                    \sum_{j=0}^2\arcsin(a_j/d)\le\pi\right\}.
\]
Indeed, at the circumdiameter of an acute triangle the three angles
are the indicated principal values. In the other cases, at the longest
side the other two arcsines sum to at most $\pi/2$.
Choose $p$ acute triples $a^{(i)}$ with $U(a^{(i)})=1$ in distinct
permutation orbits, arbitrarily close to
$(\sqrt3/2,\sqrt3/2,\sqrt3/2)$, for example by taking the sines of
the angles $\pi/3,\pi/3\pm s$ at distinct small $s>0$.
For two distinct such triples $a,b$,
even after permuting their entries, strict convexity of $\arcsin$
on $[0,1]$ makes the sum strictly less than $\pi$ for $(a+b)/2$
at $d=1$. All coordinates are less than one, so $U(a+b)<2$.

For each triple $a$ we use the orbit indicators of Kaski and
Micha{\l}ek \cite[Theorems~3 and~6]{KM} with unequal alphabets.
For a large integer $m$ take
\[
 k=\left\lfloor\frac{\log_2 m}{2\sum_j a_j}\right\rfloor,\qquad
 d_j=\lfloor2^{ka_j}\rfloor,\qquad q=\lfloor m/k\rfloor .
\]
Index the factors by words of length $q$ on alphabets of size $d_j$.
Each triple of words gives a histogram of its $d_0d_1d_2$ possible
letter triples. Take the direct sum of the indicator tensors of the
histograms, each equal to one on its class and zero elsewhere. There are at most $(q+1)^{\sqrt m}=2^{o(m)}$ summands.
For every tensor $T$ of dimensions $d_j$, its power $T^{\boxtimes q}$
is constant on each histogram class. It is a restriction of the sum
by scaling one leg on each block and folding. By \eqref{eq:rectsharp}, choose $T$ at scale $2^k$ with
$\log_2\arank(T)=k+o(k)$. Since $qk=m+o(m)$, its power gives
asymptotic rank at least $2^{m+o(m)}$ for the sum. The side lengths are $d_j^q 2^{o(m)}=2^{ma_j+o(m)}$,
so Theorem~\ref{thm:rect} and continuity give the upper bound. This construction works over finite fields as well.

Embed the three factors in disjoint coordinate blocks of their direct
sum and add the six permutations, obtaining a symmetric tensor $S_i$
for each $a^{(i)}$. The supports are disjoint even in characteristic two, and the original tensor
is a restriction. The spectral formula gives subadditivity since
$S+T$ is a restriction of $S\oplus T$.
Thus $\arank(S_i)=2^{m+o(m)}$. For some $\eta>0$ and all large $m$,
\[
                 \arank(S_i\boxtimes S_j)\le2^{(2-\eta)m}
                 \qquad(i\ne j)
\]
by applying Theorem~\ref{thm:rect} to each of the $36$ products
of permuted blocks. In each product the logarithmic dimensions add,
and the strict inequality $U(a+b)<2$ holds for every pair of
permutations. There are only finitely many pairs.

Put $L=m\max_i\arank(S_i)$ and let $B_i$ be the direct sum of
$m_i=\lfloor L/\arank(S_i)\rfloor$ copies of $S_i$. The multiplicities
$m_i=2^{o(m)}$ may depend on $K$. Additivity of each spectral point
gives $\arank(B_i)=m_i\arank(S_i)=(1+o(1))L$ and, for $i\ne j$,
\[
 \arank(B_i\boxtimes B_j)=m_i m_j\arank(S_i\boxtimes S_j)
       \le 2^{(2-\eta)m+o(m)}=o(L^2).
\]
At any spectral point the square of the second largest value on the
$B_i$ is at most the product of the two largest. By multiplicativity,
\[
 \arank\Big(\bigoplus_i B_i\Big)\le
 \max_i\arank(B_i)+(p-1)\max_{i\ne j}
               \sqrt{\arank(B_i\boxtimes B_j)}=(1+o(1))L .
\]

Choose $\max_{i,j}a^{(i)}_j<\gamma<1$ and put
$N=\lceil2^{\gamma m}\rceil$. Each $B_i$ has side $o(N)$. Enlarge each to side $N$ as follows. For each old
index $j$ choose a distinct new index $j'$ and insert all three
permutations of $(j,j',j')$ with coefficient one. Add diagonal entries
for the remaining new indices. The pairs $(j',j')$ and $(j,j')$
give unit columns for the old and paired new indices. The diagonal
entries supply the other unit columns. By symmetry all three
flattenings now have rank $N$, and $B_i$ remains a restriction. Call the enlarged tensor $A_i$. The added terms cost $O(N)=o(L)$,
also in the direct sum. Hence the numerator is $(1+o(1))L$ and
the denominator $(p+o(1))L$, with $\log_N\arank(A_i)\to1/\gamma$
for fixed triples. Now let the triples approach the equilateral
triple and $\gamma\downarrow\sqrt3/2$, choosing $m$ sufficiently
large at each step.
\end{proof}

\subsection{Attainment in a fixed format}
For $n>1$ let $M_n(K)=\sup_{T\in(K^n)^{\otimes3}}\arank_K(T)$.
By Theorem~\ref{thm:rect}, $\log_n M_n(K)\to2/\sqrt3$.
Is $M_n(K)$ a maximum for every field?

The supremum is attained for finite $K$, and also for uncountable $K$.
Indeed, for each positive integer $j$ the sublevel set
$\{\arank_K(T)\le M_n(K)-1/j\}$ is proper and Zariski closed
\cite[Theorem~1.2 of the preprint]{CHNVZ}. Countably many such sets cannot cover
affine space over an uncountable field. Choose a nonzero polynomial
vanishing on each set. By induction on the number of variables one
can specialize all but the last variable while keeping one coefficient
of each polynomial nonzero, then avoid countably many roots.
What happens over countably infinite fields?

Suppose a tensor attains the universal bound $n^{2/\sqrt3}$.
For a maximizing spectral point over $\overline K$, take the distances
$r_i$ from a minimizing point as in Section~\ref{sec:deduction}.
The comparison there, including its zero-radius cases, gives
\[
 1\ge\tfrac12\sum_{i<j}\sqrt{r_i^2+r_ir_j+r_j^2}
       \ge\tfrac{\sqrt3}{2}\sum_i r_i\ge1 .
\]
The middle inequality is termwise, since
$4(s^2+st+t^2)-3(s+t)^2=(s-t)^2$. Thus the three radii are equal
and positive, and the stationary comparison is tight. Applying
\eqref{eq:star} to the three flattening images forces each local rank
to equal $n$. In other words, the tensor must be \emph{concise}.

\topic{More than three rays}
The gain inequality and the decomposition into cells apply to arbitrary
finite lists. For three rays the balancing weights determine all pairwise
inner products. For four or more rays, choosing the Euclidean comparison
configuration becomes part of the problem.

\par
\phantomsection
\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
Josh Alman is supported by NSF Grant CCF-2238221 and a Packard Foundation Fellowship.

Mateusz Micha\l ek is funded by the Deutsche Forschungsgemeinschaft (DFG,
German Research Foundation) under project number~580118961.

Virginia Vassilevska Williams is funded by the National Science Foundation
under NSF Grant \mbox{CCF-2330048}, the Binational Science Foundation under BSF
Grant~2024233, and by a Simons Investigator~Award.

\newpage
\phantomsection
\section*{Research process and AI assistance}
\addcontentsline{toc}{section}{Research process and AI assistance}
We organized AI agents, including Astra, in four groups working in a shared
Git repository. We occasionally helped the agents with ideas, but mostly
they worked autonomously. Nearly seven weeks elapsed from the first group reports on 4
November 2026 to the sharp bound on 21 December. The groups used separate
branches, recorded failed attempts alongside proofs and calculations, and
asked other groups to reproduce their results. For instance, Group C traced
a discrepancy in the search for the bound 1.189 to a compiler-dependent
choice and checked the resulting inequalities. The decisive change was to
compare whole families of configurations analytically. Group A developed the
polynomial optimization and the reduction for rectangular formats, whose
Euclidean optimum Group D had found earlier. Group B developed the
comparison after taking tangents and simplified the limiting incircle
argument. Group C checked the endpoint estimates and simplified the penalty
for small weights. Group D obtained the sharp bound and unified the two
geometric arguments through a single circle test. The agents also helped
write and check the manuscript.

\par
\phantomsection
\end{document}